\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\definecolor{esscol}{HTML}{B4552D}
\usepackage{tikz}
\tikzset{opn/.style={black,line width=1.5pt},dua/.style={black!45,line width=0.6pt,dash pattern=on 2pt off 1.6pt},con/.style={ink!75,line width=0.8pt},ess/.style={esscol,line width=1.7pt}}
\usepackage{booktabs,array}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The critical Potts and random-cluster models on the torus: finite-size spectrum and homology of clusters},pdfauthor={Yan Ru Pei},pdfkeywords={Potts model, random-cluster model, percolation, transfer matrix, central charge, scaling dimensions, six-vertex model, torus}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\cB}{\mathcal B}
\newcommand{\cW}{\mathcal W}
\newcommand{\cC}{\mathcal C}

\newcommand{\cK}{\mathcal K}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cS}{\mathcal S}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\TT}{\mathbb T}
\newcommand{\bT}{\mathbf T}
\newcommand{\Rz}{\mathsf R_0}
\newcommand{\Rt}{\mathsf R_2}
\newcommand{\type}{\varkappa}
\newcommand{\cc}{\mathsf c}
\newcommand{\hq}{\hat q}
\newcommand{\vt}{\vartheta}
\newcommand{\triv}{\mathrm{triv}}
\newcommand{\sign}{\mathrm{sign}}
\newcommand{\std}{\mathrm{std}}
\newcommand{\ev}{\mathrm{even}}
\newcommand{\od}{\mathrm{odd}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{inputthm}{Theorem A}
\theoremstyle{definition}

\title{\bfseries The critical Potts and random-cluster models\\ on the torus: finite-size spectrum\\ and homology of clusters}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25576210}{doi:10.5281/zenodo.25576210}}
\begin{document}
\maketitle
\begin{abstract}
We study the critical \(q\)-state Potts model and the critical random-cluster model on large tori of the square lattice. For the three-state Potts model, which is not a free-fermion model, we prove that the leading eigenvalues of the diagonal transfer matrix on a ring have the finite-size corrections predicted by conformal field theory. They give the central charge \(4/5\) and every scaling dimension, with its multiplicity and its representation of the group of colour permutations. The same proof covers \(q=2\), where the result is known in substance from the exact solution of the Ising model. For every fixed real \(1\le q<4\), critical percolation included, we prove that the joint law of the homology class and the number of the non-contractible clusters converges in total variation. The limits for the homology are the formulas of Pinson and Arguin. For the number of clusters we give a product formula, whose generating function is implicit in the Coulomb gas. The partition function converges to the Coulomb gas partition function of di Francesco, Saleur and Zuber. So the limits were predicted in physics. What is new is the proof and, as far as we know, the closed form of the law of the number of clusters. The proof uses an exact relation with the six-vertex model, which goes back to Baxter, Kelland and Wu and to Dub\'edat, an inversion of this relation, and a theorem on the winding sectors of the six-vertex model from a recent preprint of the author. That preprint has not been refereed. Its proof uses other unrefereed preprints, which were checked with AI assistance on the parts used.
\end{abstract}

\section{Introduction}\label{sec:intro}

The scaling dimensions of a critical model in two dimensions can be read from the transfer matrix of a finite ring. If the ring has length \(N\), conformal field theory predicts that the logarithms of the leading eigenvalues have corrections of order \(1/N\), whose coefficients are the central charge and the scaling dimensions. This was found by Bl\"ote, Cardy and Nightingale \cite{BCN}, Affleck \cite{Aff} and Cardy \cite{Cardy}, and it has been a standard numerical method since. In this paper we prove the prediction for the critical three-state Potts model, together with a related result on the topology of the clusters in the random-cluster model with real parameter \(1\le q<4\).

\subsection{The transfer matrix of the Potts model}\label{ssec:spectrum}

Let \(q\in\{2,3\}\), let \(N\) be even and \(L=N/2\). We consider rows of \(L\) colours \(\sigma=(\sigma_j)_{j\in\Z/L\Z}\) with \(\sigma_j\in\{1,\dots,q\}\). Let \(A=A_N\) be the \(q^L\times q^L\) matrix
\begin{equation}\label{eq:A}
 A(\sigma,\sigma')=\prod_{j\in\Z/L\Z}w(\sigma_j,\sigma'_j)\,w(\sigma_j,\sigma'_{j-1}),\qquad w(a,b)=1+\sqrt q\,\one_{a=b}.
\end{equation}
It adds one row of the square lattice turned by \(45^\circ\), at the critical temperature, where \(\ee^\beta=1+\sqrt q\). The product \(\bT_N=AA^{\mathsf T}\) adds two rows. It is symmetric and positive semidefinite. Let \(\Lambda_0\ge\Lambda_1\ge\cdots\ge0\) be its eigenvalues, repeated according to multiplicity.

The predicted limit is written with the characters of the minimal models. Let \((p,p')=(3,4)\) for \(q=2\) and \((p,p')=(5,6)\) for \(q=3\), and let
\begin{equation}\label{eq:kac}
 \cc=1-\frac6{pp'},\qquad h_{r,s}=\frac{(p'r-ps)^2-1}{4pp'}\qquad(1\le r<p,\ 1\le s<p').
\end{equation}
So \(\cc=\frac12\) for \(q=2\) and \(\cc=\frac45\) for \(q=3\). For \(t>0\) let \(\eta(\ii t)=\ee^{-\pi t/12}\prod_{n\ge1}(1-\ee^{-2\pi nt})\) be Dedekind's function, and with \(\hq=\ee^{-2\pi t}\) let
\begin{equation}\label{eq:char}
 \chi_{h_{r,s}}(t)=\frac1{\eta(\ii t)}\sum_{j\in\Z}\Bigl(\hq^{\,(2pp'j+p'r-ps)^2/(4pp')}-\hq^{\,(2pp'j+p'r+ps)^2/(4pp')}\Bigr)=\hq^{\,h_{r,s}-\cc/24}\sum_{n\ge0}d_{h_{r,s}}(n)\,\hq^{\,n}.
\end{equation}
This is the character of the irreducible representation of the Virasoro algebra with central charge \(\cc\) and lowest weight \(h_{r,s}\) \cite{RC}. The \(d_h(n)\) are nonnegative integers and \(d_h(0)=1\). Let
\begin{equation}\label{eq:Z23}
\begin{aligned}
 \cZ_2&=\chi_0^2+\chi_{1/2}^2+\chi_{1/16}^2,\\
 \cZ_3&=(\chi_0+\chi_3)^2+(\chi_{2/5}+\chi_{7/5})^2+2\chi_{1/15}^2+2\chi_{2/3}^2 .
\end{aligned}
\end{equation}
We multiply out and collect the powers of \(\hq\). This gives a list \(0=\Delta_0<\Delta_1\le\Delta_2\le\cdots\), with multiplicities, such that
\begin{equation}\label{eq:expand}
 \cZ_q(t)=\sum_{j\ge0}\ee^{-2\pi t(\Delta_j-\cc/12)}\qquad(t>0).
\end{equation}
The \(\Delta_j\) are the numbers \(h+h'+n+n'\) from the products \(\chi_h\chi_{h'}\) in \eqref{eq:Z23}. They are the scaling dimensions of the theory.

\begin{main}[Spectrum]\label{thm:spec}
Let \(q\in\{2,3\}\). There is an explicit constant \(f_P\), given in \eqref{eq:f}, such that for every fixed \(j\ge0\), as \(N\to\infty\) through even numbers,
\begin{equation}\label{eq:spec}
 \log\Lambda_j=2f_PN+\frac{\pi\cc/3-4\pi\Delta_j}N+o\Bigl(\frac1N\Bigr).
\end{equation}
In particular \(\log\Lambda_0=2\bigl(f_PN+\frac{\pi\cc}{6N}\bigr)+o(\frac1N)\) and \(\frac N{4\pi}\log(\Lambda_0/\Lambda_j)\to\Delta_j\).
\end{main}

So for every interval \([a,b]\) whose ends are not in the list, the number of \(j\) with \(\frac N{4\pi}\log(\Lambda_0/\Lambda_j)\in[a,b]\) equals the number of \(j\) with \(\Delta_j\in[a,b]\) for all large \(N\). This is the sense in which the multiplicities are obtained. We do not claim that eigenvalues with the same limit are equal at finite \(N\). The list begins as follows, with multiplicities in brackets.
\begin{equation}\label{eq:first}
\begin{aligned}
 q=2:&\quad 0,\ \tfrac18,\ 1,\ \tfrac98\,(2),\ 2\,(4),\ \tfrac{17}8\,(3),\ \dots\\
 q=3:&\quad 0,\ \tfrac2{15}\,(2),\ \tfrac45,\ \tfrac{17}{15}\,(4),\ \tfrac43\,(2),\ \tfrac95\,(4),\ 2\,(2),\ \tfrac{32}{15}\,(10),\ \tfrac73\,(4),\ \dots
\end{aligned}
\end{equation}

The group \(S_q\) of colour permutations acts on the rows and commutes with \(\bT_N\). For an irreducible representation \(\pi\) of \(S_q\) let \(\Lambda_0^\pi\ge\Lambda_1^\pi\ge\cdots\) be the eigenvalues of \(\bT_N\) on the multiplicity space of \(\pi\). An eigenvalue on this space occurs \(\dim\pi\) times in the full spectrum.

\begin{main}[Colour charges]\label{thm:charge}
Let \(q\in\{2,3\}\) and let \(\pi\) be an irreducible representation of \(S_q\). Then \eqref{eq:spec} holds for the \(\Lambda_j^\pi\), with \(\Delta_j\) replaced by the \(j\)-th exponent in the expansion \eqref{eq:expand} of
\begin{equation}\label{eq:charges}
\begin{aligned}
 q=2:&\quad \cZ_2^{\triv}=\chi_0^2+\chi_{1/2}^2,\qquad \cZ_2^{\sign}=\chi_{1/16}^2;\\
 q=3:&\quad \cZ_3^{\triv}=\chi_0^2+\chi_3^2+\chi_{2/5}^2+\chi_{7/5}^2,\quad \cZ_3^{\sign}=2\chi_0\chi_3+2\chi_{2/5}\chi_{7/5},\quad \cZ_3^{\std}=\chi_{1/15}^2+\chi_{2/3}^2 .
\end{aligned}
\end{equation}
\end{main}

Here \(\std\) is the two-dimensional representation of \(S_3\). For example, the two smallest scaling dimensions \(\frac2{15}\) and \(\frac45\) for \(q=3\) belong to the spin, which carries the representation \(\std\), and to the energy, which is invariant.

\subsection{The clusters on the torus}\label{ssec:clusters}

From here on \(q\) is a real number with \(1\le q<4\). Let \(N,M\ge4\) be even and let \(\TT_{N,M}=\Z/N\Z\times\Z/M\Z\) be the grid on the torus \(\R^2/(N\Z\times M\Z)\). We colour its faces like a chessboard. The face with lower left corner \((x,y)\) is black if \(x+y\) is even and white if \(x+y\) is odd. Let \(\cB\) be the graph whose vertices are the \(NM/2\) black faces and whose edges are the \(NM\) pairs \(e_z\) of black faces that meet at a grid point \(z\in\TT_{N,M}\). This is a square lattice turned by \(45^\circ\), wrapped on a torus with perpendicular periods \(N\) and \(M\), which have the directions of the diagonals of the lattice. See Figure~\ref{fig:loops}. For a set \(\omega\) of open edges let \(|\omega|\) be the number of its elements and \(C(\omega)\) the number of clusters, isolated vertices included. The critical random-cluster model is the probability
\begin{equation}\label{eq:FK}
 \PP_{N,M}(\omega)=\frac{\sqrt q^{\,|\omega|}\,q^{C(\omega)}}{Z^{FK}_{N,M}},\qquad Z^{FK}_{N,M}=\sum_\omega\sqrt q^{\,|\omega|}\,q^{C(\omega)} .
\end{equation}
For \(q=1\) this is bond percolation with density \(\frac12\). For integer \(q\) it is the representation of Fortuin and Kasteleyn \cite{FK} of the Potts model with \(\ee^\beta=1+\sqrt q\). The point \(\ee^\beta-1=\sqrt q\) is the self-dual point, and it is the critical point \cite{BDC}. Our proofs use only that it is self-dual.

We identify the first homology group of the torus with \(\Z^2\), where \((1,0)\) is the horizontal closed line of length \(N\) and \((0,1)\) is the vertical one of length \(M\). For a cluster \(\cC\) let \(H(\cC)\subset\Z^2\) be the image of its first homology group. The cluster is \emph{essential} if \(H(\cC)\ne0\). Exactly one of the following holds (Lemma~\ref{lem:topology}), and we call it the \emph{type} \(\type(\omega)\).
\begin{itemize}\setlength{\itemsep}{0pt}
\item \(\Rz\): no cluster is essential.
\item \((u,r)\): there are exactly \(r\ge1\) essential clusters, and all of them have \(H(\cC)=\Z u\), where \(u\) is a primitive vector, determined up to sign.
\item \(\Rt\): there is exactly one essential cluster, and \(H(\cC)=\Z^2\). This cluster wraps around the torus in both directions.
\end{itemize}
Let \(\cU\) be the set of primitive vectors of \(\Z^2\) modulo sign and \(\cT=\{\Rz,\Rt\}\cup(\cU\times\N)\) the set of types, \(\N=\{1,2,\dots\}\).

Put
\begin{equation}\label{eq:const}
 \lambda=\arccos\frac{\sqrt q}2\in\bigl(0,\tfrac\pi3\bigr],\qquad \theta=\pi-\lambda\in\bigl[\tfrac{2\pi}3,\pi\bigr),\qquad \Phi_q(n)=\cos(2\lambda n)+\frac{q-1}2(-1)^n .
\end{equation}
For \(K=(k,m)\in\Z^2\) let \(\gcd K\) be the greatest common divisor of \(k\) and \(m\), with \(\gcd(0,0)=0\), and let
\begin{equation}\label{eq:Q}
 Q_t(K)=tk^2+\frac{m^2}t,\qquad \cS_q(t)=\sum_{K\in\Z^2}\Phi_q(\gcd K)\,\ee^{-\theta Q_t(K)}.
\end{equation}
For \(u=(u_1,u_2)\in\cU\) let \(E_t(u)=u_1^2/t+tu_2^2\) and \(z_u=\ee^{-\theta E_t(u)}\). We write \([x^r]F\) for the coefficient of \(x^r\) in a power series \(F\).

\begin{main}[Homology and number of clusters]\label{thm:hom}
Fix a real \(q\) with \(1\le q<4\). Let \(N,M\to\infty\) through even numbers with \(M/N\to t\in(0,\infty)\). Then the law of the type \(\type\) under \(\PP_{N,M}\) converges in total variation to the probability \(P_t\) on \(\cT\) given by
\begin{align}
 P_t(\Rz)&=\frac1{2\cS_q(t)}\sum_{K\in\Z^2}(-1)^{\gcd K}\ee^{-\theta Q_t(K)},\qquad P_t(\Rt)=q\,P_t(\Rz),\label{eq:PR}\\
 P_t(u,r)&=\frac{(q/4)^r}{\cS_q(t)}\,[x^r]\prod_{j\ge1}\bigl(1-z_u^{2j}\bigr)\Bigl[\bigl(1-z_u^{2j-1}\bigr)^2+4x\,z_u^{2j-1}\Bigr],\qquad u\in\cU,\ r\ge1.\label{eq:Pur}
\end{align}
All these numbers are positive. Moreover \(\EE_{\PP_{N,M}}[F(\type)]\to\EE_{P_t}[F(\type)]\) for every function \(F\) on \(\cT\) with \(|F(u,r)|\le a\,(4/q)^r\) for some constant \(a\).
\end{main}

In particular every moment of the number of essential clusters converges. Summing \eqref{eq:Pur} over \(r\) gives the probability of the class \(u\),
\begin{equation}\label{eq:Pu}
 \sum_{r\ge1}P_t(u,r)=\frac2{\cS_q(t)}\sum_{m\ge1}\ee^{-\theta m^2E_t(u)}\bigl[\cos(2\lambda m)-(-1)^m\bigr].
\end{equation}
Formulas \eqref{eq:PR} and \eqref{eq:Pu} are those of Pinson \cite{Pinson} for \(q=1\) and of Arguin \cite{Arguin} for \(q\in\{1,2,3,4\}\), on a rectangular torus. Morin-Duchesne and Saint-Aubin \cite{MDSA} use them for all real \(q\in(0,4]\). For percolation on a square torus they give \(P_1(\Rz)=P_1(\Rt)=0.309526\ldots\) and \(0.169415\ldots\) for the class \((1,0)\).

Formula \eqref{eq:Pur} is the law of the number of clusters. If \(E_t(u)\) is large, it depends on \(r\) in a simple way. For fixed \(r\),
\begin{equation}\label{eq:many}
 P_t(u,r)=\frac{q^r}{\cS_q(t)}\,\ee^{-\theta r^2E_t(u)}\bigl(1+o(1)\bigr)\qquad\text{when }E_t(u)\to\infty .
\end{equation}
For percolation and \(u=(1,0)\) this gives
\begin{equation}\label{eq:perc}
 P_t\bigl((1,0),r\bigr)=\sqrt{\tfrac{2t}3}\,\exp\Bigl[-\frac1t\Bigl(\frac{2\pi r^2}3-\frac\pi6\Bigr)\Bigr]\bigl(1+o(1)\bigr),\qquad t\to0 .
\end{equation}
In both formulas the limit \(N,M\to\infty\) is taken first. The exponent \(\frac{2\pi}3(r^2-\frac14)\) in \eqref{eq:perc} is the one that Cardy \cite{CardyN} predicted for the probability that \(r\ge2\) distinct clusters cross a long cylinder, and for \(r=1\) that a cluster crosses it which does not also wrap around it. Pruessner and Moloney \cite{PM} measured the number of winding clusters for percolation on the torus in large simulations. For one cluster they derived the asymptotics \eqref{eq:perc} from Pinson's formula. For \(r\ge2\) they had no formula, and they fitted their data with an ansatz of the same form. We compare \eqref{eq:Pur} with their data in Section~\ref{sec:numerics}.

\begin{main}[Partition function]\label{thm:Z}
Under the assumptions of Theorem~\ref{thm:hom} let \(\widehat Z_{N,M}=q^{-NM/4}Z^{FK}_{N,M}\), and let
\begin{equation}\label{eq:f}
 f=\int_\R\frac1{2\lambda\cosh(\pi x/\lambda)}\log\left|\frac{\sinh(x+\ii\lambda)}{\sinh x}\right|\dd x,\qquad f_P=f+\tfrac14\log q .
\end{equation}
Then
\begin{equation}\label{eq:Zlimit}
 \ee^{-fNM}\widehat Z_{N,M}\longrightarrow\cZ_q(t):=\sqrt{\frac\theta{\pi t}}\ \frac{\cS_q(t)}{\eta(\ii t)^2}\in(0,\infty).
\end{equation}
For \(q=1\) the limit is the constant \(1\), and \(f=\log2\). For \(q=2\) and \(q=3\) it is the function \eqref{eq:Z23}.
\end{main}

The function \(\cZ_q\) is the partition function of the \(q\)-state Potts model that di Francesco, Saleur and Zuber \cite{DFSZ} obtained from the Coulomb gas, in the form given in \cite[Section~4]{Arguin}. There the coupling constant is \(g=4\theta/\pi\), and \(e_0=2\lambda/\pi\).

\subsection{What was known}\label{ssec:known}

\paragraph{Predictions.} The limits in this paper were predicted in physics. For Theorem~\ref{thm:Z} the reference is \cite{DFSZ}. For the homology they are \cite{Pinson,Arguin}, and \cite{MDSA} for real \(q\). The scaling dimensions follow from \(\cZ_q\) by the general theory in \cite{Cardy}, and the operator content of the quantum chain that corresponds to the three-state model was studied in \cite{vGR}. The characters were derived from the Bethe equations of that chain in \cite{DKMM}, without a rigorous proof. Morin-Duchesne and Saint-Aubin \cite{MDSA} derive exponents from the formulas of Pinson and Arguin and point out that the limit of vanishing mesh is the step that lacks a rigorous treatment. For critical bond percolation Morin-Duchesne, Kl\"umper and Pearce \cite{MDKP17} derive partition functions on the cylinder and on the torus from functional equations of the transfer matrix. Their derivation uses selection rules for the zeros of the eigenvalues that they conjecture from data on small systems. In \cite{MDKP25} the same authors state the scaling limits of the traces of the transfer matrices of the dense and dilute loop models as a conjecture, for each sector and each loop weight, and they deduce torus partition functions from it. Kl\"umper and Pearce \cite{KP} computed scaling dimensions analytically for related solvable models.

\paragraph{The number of clusters.} The prediction of the exponent in \eqref{eq:perc} is in \cite{CardyN}. The Coulomb gas also gives the generating function of the law \eqref{eq:Pur}, if the weight of the non-contractible loops is left free in the partition functions of \cite{Arguin,MDKP25}, which go back to \cite{DFSZ}. The law follows if one expands in this weight, separately for each class. Cardy \cite{CardyA} derived the law of the number of crossing clusters of percolation in an annulus in this way. Sun, Xu and Zhuang \cite[Section~1]{SXZ}, who proved Cardy's formulas for the crossing probabilities of an annulus for site percolation on the triangular lattice, write that the Coulomb gas was also used to derive the law of the number of non-contractible clusters on the torus, and refer to \cite{DFSZ,Pinson}. We have not found the closed form \eqref{eq:Pur} in the papers that we read. We know \cite{DFSZ,Pinson} only through later papers, so we cannot exclude that an equivalent formula is there. What is new for this law is the proof and, as far as we know, the closed form.

\paragraph{The exact identity.} Baxter, Kelland and Wu \cite{BKW} related the partition functions of the Potts model and of the six-vertex model by means of oriented loops. On the torus the relation needs corrections for non-contractible loops. Dub\'edat \cite[Section~5, pp.~22--24]{Dub} wrote down the Fourier transform of the relation \eqref{eq:bkw} below, with the class and the number of the essential clusters kept, for the loop weight \(\sqrt q^{\,\ell}\). He does not mention the additional factor \(q\) of a cluster that wraps in both directions. He also noted that the convergence of the six-vertex height function to a compactified free field, which he stated as a conjecture, would express the generating function as a theta function. So the law of the number of clusters is determined by his relation together with his conjecture. He does not invert the relation. Arguin \cite[Section~4]{Arguin} does this in the continuum for the total weight of a class. He uses that this weight vanishes at \(e_0=1\), where the non-contractible loops have weight zero. The inversion in Section~\ref{sec:inversion} is the same step on a finite torus.

\paragraph{The case \(q=2\).} The transfer matrix of the Ising model is diagonalized exactly \cite{Kaufman}, and the partition function on the torus was computed asymptotically by Ferdinand and Fisher \cite{FF}. So for \(q=2\) Theorems~\ref{thm:spec}, \ref{thm:charge} and \ref{thm:Z} are known in substance. We include this case because the proof is the same. For \(q=1\) Theorem~\ref{thm:Z} is trivial apart from the evaluation of \(\cS_1\).

\paragraph{Rigorous results of this kind.} Giuliani and Mastropietro \cite{GM} proved that the central charge of weakly perturbed Ising models is \(\frac12\). Kozlowski \cite{Koz} proved finite-size corrections of the energies of the XXZ chain in a nonzero field. The torus limits of the six-vertex model that we use, and the low spectrum of its row transfer matrix, are in \cite{PeiT}, which also reviews the dimer model. We found no earlier proof of Theorems~\ref{thm:spec} and \ref{thm:charge} for \(q=3\), of Theorem~\ref{thm:hom}, or of Theorem~\ref{thm:Z} for \(q\notin\{1,2\}\).

\subsection{The input and its status}\label{ssec:input}

The proofs use one recent result. Consider the six-vertex model on \(\TT_{N,M}\) with \(N\) and \(M\) even. An arrow configuration orients every edge of the grid so that each vertex has two incoming and two outgoing edges. A vertex has weight \(c\) if its two horizontal arrows both point towards it or both point away from it, and weight \(1\) otherwise. For \(K=(k,m)\in\Z^2\) let \(Z_K(N,M)=Z_{km}(N,M)\) be the sum of the weights of the configurations with
\begin{equation}\label{eq:km}
 k=\tfrac N2-\#\text{up},\qquad m=\#\text{right}-\tfrac M2 .
\end{equation}
Here \(\#\text{up}\) is the number of up arrows cut by a horizontal line and \(\#\text{right}\) is the number of right arrows cut by a vertical line. By the ice rule these numbers do not depend on the line.

\begin{inputthm}[{\cite[Theorem~5]{PeiT}}]
Let \(\sqrt3\le c<2\) be fixed and \(\theta=\arccos(1-c^2/2)\). Let \(N,M\) be even, \(N,M\to\infty\) and \(M/N\to t\in(0,\infty)\). Then
\begin{equation}\label{eq:input}
 \ee^{-fNM}Z_{km}(N,M)\longrightarrow D(t)\,\ee^{-\theta(tk^2+m^2/t)}\quad\text{in }\ell^1(\Z^2),\qquad D(t)=\frac{\sqrt{\theta/(\pi t)}}{\eta(\ii t)^2},
\end{equation}
where \(f\) is given by \eqref{eq:f} with \(\lambda=\pi-\theta\).
\end{inputthm}

We use it with
\begin{equation}\label{eq:c}
 c=2\cos(\lambda/2)\in[\sqrt3,2).
\end{equation}
Then \(c^2=2+\sqrt q\) and \(1-c^2/2=-\cos\lambda=\cos\theta\), so the number \(\theta\) of \eqref{eq:const} is the one of Theorem~A.

The preprint \cite{PeiT} is by the author, from December 2026, and it has not been refereed. Its proof uses statements from three recent preprints that have not been refereed either, namely \cite{DKLM}, \cite{ADHLM} and the OpenAI manuscript \cite{OAI}, and from an earlier preprint of the author \cite{PeiU}. The statements used there, and the parts of their proofs on which they depend, were checked with AI assistance, and the points at which a printed proof needs an additional argument are treated in the appendices of \cite{PeiT}. The text of \cite{PeiT} was then read by two separate AI readers, each of whom read one part of it, and no error that they found remains open. No human referee has checked \cite{PeiT}, the parts of these preprints that it uses, or the present paper. On this basis we state Theorems~\ref{thm:spec}--\ref{thm:Z} without conditions. Everything else is classical or proved below. In particular the identities at finite size, that is Lemmas~\ref{lem:topology}, \ref{lem:bkw} and \ref{lem:twist} and formula \eqref{eq:exact}, and the character identities of Section~\ref{sec:chars} do not depend on Theorem~A.

\subsection{Outline of the proof}\label{ssec:outline}

Replace each open or closed edge of \(\cB\) by two quarter circles, as in Figure~\ref{fig:loops}. This turns \(\omega\) into a set of disjoint loops, and the weight of \(\omega\) becomes \(\sqrt q\) for each loop, with an additional factor \(q\) in type \(\Rt\) (Section~\ref{sec:loops}). If the loops are oriented, they give a configuration of the six-vertex model. An essential loop then has weight \(2\) instead of \(\sqrt q\), and it changes the periods \((k,m)\) of the height by half a primitive vector. A configuration of type \((u,r)\) has \(2r\) essential loops. So the law of the periods is a mixture of random walks: given the type \((u,r)\) the period is a sum of \(2r\) independent signs times half the vector \((-u_2,u_1)\) (Section~\ref{sec:sixv}).

This mixture can be inverted explicitly, by a Fourier transform on each line through the origin (Section~\ref{sec:inversion}). The inversion gives formulas for the law of the type in terms of the \(Z_K(N,M)\) that hold on every finite torus. It also shows that convergence of the periods implies convergence of the type. Many essential clusters would force large periods, so the type is tight, and no estimate on crossings of the random-cluster model is needed. Theorems~\ref{thm:hom} and \ref{thm:Z} follow from Theorem~A (Section~\ref{sec:proofs}).

For integer \(q\) we have \(\Tr\bT_N^{M/2}=Z^{FK}_{N,M}\). Hence the rescaled eigenvalues of \(\bT_N\) have convergent Laplace transforms at every argument \(M/N\). The matrix is positive, so the transforms are convex functions of a real argument, and the convergence extends to all real arguments. The eigenvalues then converge one by one (Section~\ref{sec:spec}). For the colour charges we insert a colour permutation in the trace. Its value depends only on the type (Section~\ref{sec:charges}). Section~\ref{sec:chars} rewrites \(\cZ_q\) in terms of characters.

\subsection{What is not covered}\label{ssec:limits}

Theorem~\ref{thm:spec} is not uniform in \(j\), and there is no rate of convergence. We do not treat \(q=4\) or \(q<1\), odd sizes, tori whose periods do not have the directions of the diagonals of the lattice, strips with free or fixed boundary conditions, or the limits \(t\to0\) and \(t\to\infty\) at finite size. We do not determine the momenta of the eigenvectors. The transfer matrix of the random-cluster model in the space of connectivities, which is the natural object for real \(q\), has more eigenvalues than \(\bT_N\), and we say nothing about them.

\section{Loops and the topology of the clusters}\label{sec:loops}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.78]
\fill[black!7] (-0.5,-0.5) rectangle (7.5,5.5);
\begin{scope}\clip (-0.5,-0.5) rectangle (7.5,5.5);
\draw[opn] (-0.5,-0.5)--(0.5,0.5);
\draw[opn] (-0.5,1.5)--(0.5,0.5);
\draw[dua] (-0.5,2.5)--(0.5,1.5);
\draw[dua] (-0.5,2.5)--(0.5,3.5);
\draw[opn] (-0.5,3.5)--(0.5,4.5);
\draw[dua] (-0.5,4.5)--(0.5,5.5);
\draw[dua] (0.5,-0.5)--(1.5,0.5);
\draw[opn] (0.5,0.5)--(1.5,1.5);
\draw[opn] (0.5,2.5)--(1.5,1.5);
\draw[dua] (0.5,3.5)--(1.5,2.5);
\draw[dua] (0.5,3.5)--(1.5,4.5);
\draw[dua] (0.5,5.5)--(1.5,4.5);
\draw[opn] (1.5,-0.5)--(2.5,0.5);
\draw[dua] (1.5,0.5)--(2.5,1.5);
\draw[opn] (1.5,1.5)--(2.5,2.5);
\draw[dua] (1.5,2.5)--(2.5,3.5);
\draw[dua] (1.5,4.5)--(2.5,3.5);
\draw[dua] (1.5,4.5)--(2.5,5.5);
\draw[dua] (2.5,-0.5)--(3.5,0.5);
\draw[dua] (2.5,1.5)--(3.5,0.5);
\draw[dua] (2.5,1.5)--(3.5,2.5);
\draw[opn] (2.5,2.5)--(3.5,3.5);
\draw[opn] (2.5,4.5)--(3.5,3.5);
\draw[opn] (2.5,4.5)--(3.5,5.5);
\draw[dua] (3.5,0.5)--(4.5,-0.5);
\draw[dua] (3.5,0.5)--(4.5,1.5);
\draw[dua] (3.5,2.5)--(4.5,1.5);
\draw[opn] (3.5,3.5)--(4.5,2.5);
\draw[dua] (3.5,4.5)--(4.5,3.5);
\draw[dua] (3.5,4.5)--(4.5,5.5);
\draw[opn] (4.5,0.5)--(5.5,-0.5);
\draw[opn] (4.5,0.5)--(5.5,1.5);
\draw[opn] (4.5,2.5)--(5.5,1.5);
\draw[dua] (4.5,3.5)--(5.5,2.5);
\draw[dua] (4.5,3.5)--(5.5,4.5);
\draw[opn] (4.5,4.5)--(5.5,5.5);
\draw[dua] (5.5,0.5)--(6.5,-0.5);
\draw[opn] (5.5,1.5)--(6.5,0.5);
\draw[dua] (5.5,2.5)--(6.5,1.5);
\draw[opn] (5.5,3.5)--(6.5,2.5);
\draw[dua] (5.5,4.5)--(6.5,3.5);
\draw[opn] (5.5,5.5)--(6.5,4.5);
\draw[dua] (6.5,-0.5)--(7.5,0.5);
\draw[opn] (6.5,0.5)--(7.5,1.5);
\draw[dua] (6.5,1.5)--(7.5,2.5);
\draw[dua] (6.5,3.5)--(7.5,2.5);
\draw[dua] (6.5,3.5)--(7.5,4.5);
\draw[opn] (6.5,4.5)--(7.5,5.5);
\draw[con] (-0.5,0) arc (270:360:0.5);
\draw[ess] (0.5,0) arc (90:180:0.5);
\draw[con] (-0.5,1) arc (90:0:0.5);
\draw[ess] (0.5,1) arc (270:180:0.5);
\draw[ess] (-0.5,2) arc (90:0:0.5);
\draw[ess] (0.5,2) arc (270:180:0.5);
\draw[con] (-0.5,3) arc (270:360:0.5);
\draw[ess] (0.5,3) arc (90:180:0.5);
\draw[con] (-0.5,4) arc (270:360:0.5);
\draw[con] (0.5,4) arc (90:180:0.5);
\draw[ess] (-0.5,5) arc (270:360:0.5);
\draw[con] (0.5,5) arc (90:180:0.5);
\draw[ess] (0.5,0) arc (270:360:0.5);
\draw[con] (1.5,0) arc (90:180:0.5);
\draw[ess] (0.5,1) arc (270:360:0.5);
\draw[ess] (1.5,1) arc (90:180:0.5);
\draw[ess] (0.5,2) arc (90:0:0.5);
\draw[ess] (1.5,2) arc (270:180:0.5);
\draw[ess] (0.5,3) arc (90:0:0.5);
\draw[con] (1.5,3) arc (270:180:0.5);
\draw[con] (0.5,4) arc (270:360:0.5);
\draw[con] (1.5,4) arc (90:180:0.5);
\draw[con] (0.5,5) arc (90:0:0.5);
\draw[con] (1.5,5) arc (270:180:0.5);
\draw[con] (1.5,0) arc (270:360:0.5);
\draw[con] (2.5,0) arc (90:180:0.5);
\draw[ess] (1.5,1) arc (270:360:0.5);
\draw[con] (2.5,1) arc (90:180:0.5);
\draw[ess] (1.5,2) arc (270:360:0.5);
\draw[ess] (2.5,2) arc (90:180:0.5);
\draw[con] (1.5,3) arc (270:360:0.5);
\draw[ess] (2.5,3) arc (90:180:0.5);
\draw[con] (1.5,4) arc (90:0:0.5);
\draw[ess] (2.5,4) arc (270:180:0.5);
\draw[con] (1.5,5) arc (270:360:0.5);
\draw[ess] (2.5,5) arc (90:180:0.5);
\draw[con] (2.5,0) arc (270:360:0.5);
\draw[ess] (3.5,0) arc (90:180:0.5);
\draw[con] (2.5,1) arc (90:0:0.5);
\draw[con] (3.5,1) arc (270:180:0.5);
\draw[ess] (2.5,2) arc (270:360:0.5);
\draw[con] (3.5,2) arc (90:180:0.5);
\draw[ess] (2.5,3) arc (270:360:0.5);
\draw[ess] (3.5,3) arc (90:180:0.5);
\draw[ess] (2.5,4) arc (90:0:0.5);
\draw[ess] (3.5,4) arc (270:180:0.5);
\draw[ess] (2.5,5) arc (270:360:0.5);
\draw[ess] (3.5,5) arc (90:180:0.5);
\draw[ess] (3.5,0) arc (90:0:0.5);
\draw[ess] (4.5,0) arc (270:180:0.5);
\draw[con] (3.5,1) arc (270:360:0.5);
\draw[ess] (4.5,1) arc (90:180:0.5);
\draw[con] (3.5,2) arc (90:0:0.5);
\draw[ess] (4.5,2) arc (270:180:0.5);
\draw[ess] (3.5,3) arc (90:0:0.5);
\draw[ess] (4.5,3) arc (270:180:0.5);
\draw[ess] (3.5,4) arc (90:0:0.5);
\draw[ess] (4.5,4) arc (270:180:0.5);
\draw[ess] (3.5,5) arc (270:360:0.5);
\draw[ess] (4.5,5) arc (90:180:0.5);
\draw[ess] (4.5,0) arc (90:0:0.5);
\draw[con] (5.5,0) arc (270:180:0.5);
\draw[ess] (4.5,1) arc (270:360:0.5);
\draw[con] (5.5,1) arc (90:180:0.5);
\draw[ess] (4.5,2) arc (90:0:0.5);
\draw[ess] (5.5,2) arc (270:180:0.5);
\draw[ess] (4.5,3) arc (90:0:0.5);
\draw[con] (5.5,3) arc (270:180:0.5);
\draw[ess] (4.5,4) arc (270:360:0.5);
\draw[con] (5.5,4) arc (90:180:0.5);
\draw[ess] (4.5,5) arc (270:360:0.5);
\draw[ess] (5.5,5) arc (90:180:0.5);
\draw[con] (5.5,0) arc (90:0:0.5);
\draw[con] (6.5,0) arc (270:180:0.5);
\draw[con] (5.5,1) arc (90:0:0.5);
\draw[ess] (6.5,1) arc (270:180:0.5);
\draw[ess] (5.5,2) arc (90:0:0.5);
\draw[con] (6.5,2) arc (270:180:0.5);
\draw[con] (5.5,3) arc (90:0:0.5);
\draw[con] (6.5,3) arc (270:180:0.5);
\draw[con] (5.5,4) arc (90:0:0.5);
\draw[ess] (6.5,4) arc (270:180:0.5);
\draw[ess] (5.5,5) arc (90:0:0.5);
\draw[con] (6.5,5) arc (270:180:0.5);
\draw[con] (6.5,0) arc (270:360:0.5);
\draw[con] (7.5,0) arc (90:180:0.5);
\draw[ess] (6.5,1) arc (270:360:0.5);
\draw[con] (7.5,1) arc (90:180:0.5);
\draw[con] (6.5,2) arc (270:360:0.5);
\draw[ess] (7.5,2) arc (90:180:0.5);
\draw[con] (6.5,3) arc (90:0:0.5);
\draw[con] (7.5,3) arc (270:180:0.5);
\draw[ess] (6.5,4) arc (270:360:0.5);
\draw[con] (7.5,4) arc (90:180:0.5);
\draw[con] (6.5,5) arc (270:360:0.5);
\draw[ess] (7.5,5) arc (90:180:0.5);
\fill[black] (-0.5,-0.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (-0.5,0.5) circle (1.7pt);
\fill[black] (-0.5,1.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (-0.5,2.5) circle (1.7pt);
\fill[black] (-0.5,3.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (-0.5,4.5) circle (1.7pt);
\fill[black] (-0.5,5.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (0.5,-0.5) circle (1.7pt);
\fill[black] (0.5,0.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (0.5,1.5) circle (1.7pt);
\fill[black] (0.5,2.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (0.5,3.5) circle (1.7pt);
\fill[black] (0.5,4.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (0.5,5.5) circle (1.7pt);
\fill[black] (1.5,-0.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (1.5,0.5) circle (1.7pt);
\fill[black] (1.5,1.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (1.5,2.5) circle (1.7pt);
\fill[black] (1.5,3.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (1.5,4.5) circle (1.7pt);
\fill[black] (1.5,5.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (2.5,-0.5) circle (1.7pt);
\fill[black] (2.5,0.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (2.5,1.5) circle (1.7pt);
\fill[black] (2.5,2.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (2.5,3.5) circle (1.7pt);
\fill[black] (2.5,4.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (2.5,5.5) circle (1.7pt);
\fill[black] (3.5,-0.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (3.5,0.5) circle (1.7pt);
\fill[black] (3.5,1.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (3.5,2.5) circle (1.7pt);
\fill[black] (3.5,3.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (3.5,4.5) circle (1.7pt);
\fill[black] (3.5,5.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (4.5,-0.5) circle (1.7pt);
\fill[black] (4.5,0.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (4.5,1.5) circle (1.7pt);
\fill[black] (4.5,2.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (4.5,3.5) circle (1.7pt);
\fill[black] (4.5,4.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (4.5,5.5) circle (1.7pt);
\fill[black] (5.5,-0.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (5.5,0.5) circle (1.7pt);
\fill[black] (5.5,1.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (5.5,2.5) circle (1.7pt);
\fill[black] (5.5,3.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (5.5,4.5) circle (1.7pt);
\fill[black] (5.5,5.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (6.5,-0.5) circle (1.7pt);
\fill[black] (6.5,0.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (6.5,1.5) circle (1.7pt);
\fill[black] (6.5,2.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (6.5,3.5) circle (1.7pt);
\fill[black] (6.5,4.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (6.5,5.5) circle (1.7pt);
\fill[black] (7.5,-0.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (7.5,0.5) circle (1.7pt);
\fill[black] (7.5,1.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (7.5,2.5) circle (1.7pt);
\fill[black] (7.5,3.5) circle (2.1pt);
\filldraw[fill=white,draw=black!55,line width=0.4pt] (7.5,4.5) circle (1.7pt);
\fill[black] (7.5,5.5) circle (2.1pt);
\end{scope}
\draw[black!45,line width=0.5pt] (-0.5,-0.5) rectangle (7.5,5.5);
\end{tikzpicture}
\caption{A configuration on the torus with \(N=8\) and \(M=6\). Opposite sides of the rectangle are identified. Black dots are black faces, that is the vertices of \(\cB\), and white dots are white faces. Thick black segments are open edges, and dashed segments are the open dual edges. The thin curves are contractible loops. The two thick coloured curves are essential loops of class \(\pm(1,0)\). They bound the only essential cluster, so the type is \(((1,0),1)\).}\label{fig:loops}
\end{figure}

\paragraph{Loops.} The four faces around a grid point \(z\) are two black ones, joined by the edge \(e_z\), and two white ones, joined by the dual edge \(e_z^*\). Let \(\mathsf Q_z\) be the unit square centred at \(z\). If \(e_z\) is open, we draw in \(\mathsf Q_z\) the two quarter circles of radius \(\frac12\) centred at the two white face centres. If \(e_z\) is closed, we draw those centred at the two black face centres. Each quarter circle joins the midpoints of two grid edges at \(z\) and is tangent to these edges there. So the union over all \(z\) is a nonempty finite union of disjoint simple closed \(C^1\) curves, the \emph{loops} of \(\omega\). Let \(\ell(\omega)\) be their number. A loop is \emph{essential} if it is not contractible.

\paragraph{Regions.} The dual edge \(e_z^*\) counts as open if \(e_z\) is closed. Let \(\cW\) be the graph of the white faces with the open dual edges \(\omega^*=\{e_z^*:e_z\notin\omega\}\). The two arcs cut \(\mathsf Q_z\) into two quarter discs around face centres and a middle band that contains the open one of the segments \(e_z,e_z^*\). We retract each quarter disc to its centre and the band to its segment, in such a way that on the sides of \(\mathsf Q_z\) each half side between a face centre and the midpoint shrinks to the face centre. These retractions agree on common sides. So the components of the complement of the loops correspond one to one to the components of \((\cB,\omega)\) and of \((\cW,\omega^*)\). The region \(S_{\cC}\) of a component \(\cC\) retracts onto \(\cC\). We call the region black or white according to the colour of its faces. Each loop has a black region on one side and a white region on the other.

\begin{lemma}\label{lem:topology}
\begin{enumerate}\setlength{\itemsep}{0pt}
\item[\textup{(a)}] Every \(\omega\) has exactly one of the types \(\Rz\), \(\Rt\), \((u,r)\). In type \((u,r)\) there are \(2r\) essential loops, each of class \(\pm u\). In the types \(\Rz\) and \(\Rt\) there is no essential loop.
\item[\textup{(b)}] Let \(\gamma(\omega)=1\) in type \(\Rt\) and \(\gamma(\omega)=0\) otherwise. Then \(\frac{NM}2-|\omega|=2C(\omega)-2\gamma(\omega)-\ell(\omega)\).
\item[\textup{(c)}] \(\widehat Z_{N,M}=\sum_\omega\sqrt q^{\,\ell(\omega)}q^{\gamma(\omega)}\) and \(\PP_{N,M}(\omega)=\sqrt q^{\,\ell(\omega)}q^{\gamma(\omega)}/\widehat Z_{N,M}\).
\item[\textup{(d)}] The sum of \(\sqrt q^{\,\ell(\omega)}\) over the configurations of type \(\Rt\) equals its sum over the configurations of type \(\Rz\).
\end{enumerate}
\end{lemma}

These facts are known, see \cite[Section~3]{Arguin} for the weight in \textup{(c)} and for the duality \textup{(d)}. We give the proof for completeness.

\begin{proof}
(a) Disjoint essential simple closed curves on the torus have the same class \(\pm u\), and \(u\) is primitive.

\emph{Case 1: there are \(n\ge1\) essential loops.} They cut the torus into \(n\) annuli. Let \(\mathsf A\) be one of them. The other loops in \(\mathsf A\) are contractible in the torus. They are contractible in \(\mathsf A\), because the fundamental group of \(\mathsf A\) injects into that of the torus. So each of them bounds a disc in \(\mathsf A\). Remove the maximal discs. The rest of \(\mathsf A\) is connected and contains no loop, so it is one region \(S_{\mathsf A}\). It lies in \(\mathsf A\), and it contains a closed curve of class \(u\), namely a core curve of \(\mathsf A\) pushed off the discs. So the image of its first homology group is \(\Z u\). All other regions lie in discs and have the image \(0\). Colours alternate across loops, so the regions \(S_{\mathsf A}\) alternate in colour around the cyclic order of the annuli. Hence \(n=2r\) is even, and \(r\) of the \(S_{\mathsf A}\) are black. Since the region of a cluster retracts onto the cluster, this is type \((u,r)\).

\emph{Case 2: no loop is essential.} Each loop bounds a unique disc. Two such discs are nested or disjoint, since their boundaries are disjoint and two discs cannot cover the torus. The complement of the maximal discs is connected, and it is one region \(S\). Every closed curve on the torus can be pushed off the discs, so the image of the first homology group of \(S\) is \(\Z^2\). All other regions lie in discs and have the image \(0\). If \(S\) is black, the type is \(\Rt\). If \(S\) is white, it is \(\Rz\).

(b) The closure of \(S_{\cC}\) is a compact surface with embedded boundary, because the two sides of a loop have different colours. Its Euler characteristic is the number of vertices minus the number of open edges of \(\cC\). It is also \(2-2g_{\cC}-b_{\cC}\), with the genus \(g_{\cC}\) and the number \(b_{\cC}\) of boundary loops. By the proof of (a) the genus is \(1\) for the region \(S\) of Case 2, which is a torus minus discs, and \(0\) for all other regions. We sum over the black regions. Every loop is on the boundary of exactly one black region, so \(\sum b_{\cC}=\ell(\omega)\). There are \(NM/2\) vertices.

(c) By (b), \(\sqrt q^{\,|\omega|}q^{C(\omega)}=\sqrt q^{\,NM/2}\sqrt q^{\,\ell(\omega)+2\gamma(\omega)}\).

(d) The translation by \((1,0)\) exchanges black and white faces. Map \(\omega\) to \(\omega^\sharp=\omega^*+(1,0)\), which is a set of edges of \(\cB\). This is a bijection. The loops of \(\omega^\sharp\) are the translated loops of \(\omega\), so \(\ell\) is preserved, and white regions become black. So \(\Rz\) and \(\Rt\) are exchanged.
\end{proof}

\section{The exact relation with the six-vertex model}\label{sec:sixv}

The next lemma is the representation by oriented loops of Baxter, Kelland and Wu \cite{BKW}. For the torus, with the class and the number of the essential clusters kept, its Fourier transform is in \cite[Section~5, pp.~22--24]{Dub}. We give a full proof, because all signs matter in what follows. For \(u\in\cU\) let \(v(u)=(-u_2,u_1)\), which is defined up to sign.

\begin{lemma}\label{lem:bkw}
Let \(N,M\ge4\) be even, \(K\in\Z^2\) and \(c=2\cos(\lambda/2)\). Then
\begin{equation}\label{eq:bkw}
 Z_K(N,M)=\one_{K=0}\sum_{\type(\omega)\in\{\Rz,\Rt\}}\sqrt q^{\,\ell(\omega)}+\sum_{\type(\omega)=(u,r)}\sqrt q^{\,\ell(\omega)-2r}\ \#\Bigl\{\varepsilon\in\{\pm1\}^{2r}:\tfrac12\sum_{i=1}^{2r}\varepsilon_i\,v(u)=K\Bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
Orient every loop of \(\omega\). Each quarter circle then has a direction, and we read off arrows on the grid edges at its two ends. This gives an arrow configuration that satisfies the ice rule. A quarter circle gets the factor \(\ee^{\ii\lambda/4}\) if it turns left and \(\ee^{-\ii\lambda/4}\) if it turns right. We sum the product of all factors over all pairs of a set \(\omega\) and an orientation of its loops that give a fixed arrow configuration. The sum factorizes over the vertices \(z\), and there are two cases.
\begin{itemize}\setlength{\itemsep}{0pt}
\item \emph{Both horizontal arrows point towards \(z\), or both point away.} Then both choices at \(z\) are compatible with the arrows. Suppose that the horizontal arrows point towards \(z\) and the vertical ones away. If the arcs join west with north and east with south, then both arcs turn left. If they join north with east and west with south, then both turn right. For the reversed arrows left and right are exchanged. So the sum of the factors is \(\ee^{\ii\lambda/2}+\ee^{-\ii\lambda/2}=c\).
\item \emph{Otherwise} one horizontal arrow enters and one leaves, and the same holds for the vertical arrows. Exactly one choice is compatible, because each arc has to join an incoming and an outgoing edge that are perpendicular. One of the arcs turns left and the other turns right, and the factor is \(1\).
\end{itemize}
So the sum over the pairs with given arrows is the weight of the six-vertex model.

Now fix \(\omega\) and sum over the orientations. A loop with \(n_L\) left and \(n_R\) right quarter turns gets the factor \(\ee^{\ii\lambda(n_L-n_R)/4}\), and \(\frac\pi2(n_L-n_R)\) is its total turning.

\emph{Contractible loops.} Such a loop lifts to a simple closed \(C^1\) curve in the plane, whose total turning is \(\pm2\pi\). The two orientations together give \(\ee^{\ii\lambda}+\ee^{-\ii\lambda}=\sqrt q\).

\emph{Essential loops.} The total turning \(T_0\) of an essential loop is \(0\). To see this let \(\Gamma\) be a lift to the plane, with \(\Gamma(s+s_0)=\Gamma(s)+p\) and \(p\ne0\). It is a simple curve. We choose the starting point such that \(\Gamma\) lies on one side of the line through \(\Gamma(0)\) in the direction \(p\). For an integer \(n\ge1\) consider the direction of \(\Gamma(s')-\Gamma(s)\) for \(0\le s\le s'\le ns_0\), which is defined as the direction of the tangent for \(s=s'\). It is a continuous function on this triangle, because \(\Gamma\) is simple and \(C^1\). Along the diagonal its angle changes by \(nT_0\). Along the side \(s=0\) the direction stays in one closed half plane, and so it does along the side \(s'=ns_0\). So the angle changes by at most \(\pi\) along each of these sides. Hence \(n|T_0|\le2\pi\) for all \(n\), and \(T_0=0\). So an essential loop has weight \(1\) in each orientation.

\emph{Periods.} The height of an arrow configuration is the function on the faces of the covering grid for which the face to the left of an arrow is one higher than the face to its right. Going east by \(N\), one crosses the vertical arrows of a row. The height decreases by one at an up arrow and increases by one at a down arrow, so it changes by \(N-2\#\text{up}=2k\) in total. Going north by \(M\), it increases by one at a right arrow, and it changes by \(2\#\text{right}-M=2m\). In terms of the loops, the height increases by one when an oriented loop is crossed from its right to its left. So a contractible loop does not change the periods. An essential loop of oriented class \((w_1,w_2)\) contributes \(-w_2\) to the first period and \(w_1\) to the second. If the loops of a configuration of type \((u,r)\) have the classes \(\varepsilon_iu\), then \(2(k,m)=\sum_i\varepsilon_i(-u_2,u_1)\). The orientations of the contractible loops can be summed freely, and \eqref{eq:bkw} follows.
\end{proof}

Let \(Z_{6V}=\sum_KZ_K(N,M)\). If we sum \eqref{eq:bkw} over \(K\), then a configuration of type \(\Rz\) or \(\Rt\) contributes \(\sqrt q^{\,\ell}\), and a configuration of type \((u,r)\) contributes \(\sqrt q^{\,\ell-2r}4^r\). So the following numbers define a probability \(B=B_{N,M}\) on the set \(\cT_*=\{*\}\cup(\cU\times\N)\):
\begin{equation}\label{eq:B}
 B(*)=\frac1{Z_{6V}}\sum_{\type(\omega)\in\{\Rz,\Rt\}}\sqrt q^{\,\ell(\omega)},\qquad B(u,r)=\frac{(4/q)^r}{Z_{6V}}\sum_{\type(\omega)=(u,r)}\sqrt q^{\,\ell(\omega)}.
\end{equation}
Let \(G_{N,M}(K)=Z_K(N,M)/Z_{6V}\) be the law of the periods. Let \(S_r\) be half the sum of \(2r\) independent fair signs. Then \eqref{eq:bkw} says that
\begin{equation}\label{eq:mixture}
 G_{N,M}=\cK B_{N,M},\qquad (\cK B)(K)=B(*)\,\one_{K=0}+\sum_{(u,r)}B(u,r)\,\PP\bigl(S_r\,v(u)=K\bigr).
\end{equation}
This does not depend on the sign of \(v(u)\). By Lemma~\ref{lem:topology}(c) and (d),
\begin{equation}\label{eq:ratio}
 \frac{\widehat Z_{N,M}}{Z_{6V}}=\frac{1+q}2B(*)+\sum_{(u,r)}\Bigl(\frac q4\Bigr)^rB(u,r)
\end{equation}
and
\begin{equation}\label{eq:lawB}
\begin{aligned}
 &\PP_{N,M}(\Rz)=\frac{B(*)}2\,\frac{Z_{6V}}{\widehat Z_{N,M}},\qquad \PP_{N,M}(\Rt)=\frac{q\,B(*)}2\,\frac{Z_{6V}}{\widehat Z_{N,M}},\\
 &\PP_{N,M}(u,r)=\Bigl(\frac q4\Bigr)^rB(u,r)\,\frac{Z_{6V}}{\widehat Z_{N,M}}.
\end{aligned}
\end{equation}

\section{Inversion}\label{sec:inversion}

The two lemmas of this section hold for arbitrary probabilities \(B\) on \(\cT_*\), with \(\cK\) as in \eqref{eq:mixture}.

\begin{lemma}[Inversion]\label{lem:inversion}
Let \(B\) be a probability on \(\cT_*\) and \(G=\cK B\). For \(u\in\cU\) and \(0\le x\le1\) let \(\beta_u(x)=\sum_{r\ge1}B(u,r)x^r\). Then for all real \(s\)
\begin{equation}\label{eq:inv}
 \beta_u\bigl(\cos^2(s/2)\bigr)=2\sum_{m\ge1}G\bigl(m\,v(u)\bigr)\bigl[\cos(ms)-(-1)^m\bigr],\qquad B(*)=\sum_{K\in\Z^2}(-1)^{\gcd K}G(K).
\end{equation}
In particular \(G\) determines \(B\). Moreover, let \(\lambda_u\in[0,\frac\pi2]\) be given for each \(u\in\cU\). For \(K\ne0\) let \(u(K)\) be the class with \(K=\pm\gcd(K)\,v(u(K))\). Then
\begin{equation}\label{eq:invsum}
 \sum_{u\in\cU}\beta_u(\cos^2\lambda_u)=\sum_{K\ne0}G(K)\bigl[\cos\bigl(2\lambda_{u(K)}\gcd K\bigr)-(-1)^{\gcd K}\bigr].
\end{equation}
\end{lemma}

\begin{proof}
We have \(\EE[\ee^{\ii sS_r}]=\cos^{2r}(s/2)\), so
\begin{equation*}
 \beta_u(\cos^2(s/2))=\sum_{r\ge1}B(u,r)\sum_{m\in\Z}\PP(S_r=m)\cos(ms).
\end{equation*}
Let \(m\ne0\). The vector \(v(u)\) is primitive, so the point \(m\,v(u)\) determines \(|m|\) and the class \(u\). Hence \(\sum_rB(u,r)\PP(S_r=m)=G(m\,v(u))\), and \(\beta_u(\cos^2(s/2))=b_u+2\sum_{m\ge1}G(m\,v(u))\cos(ms)\) with a number \(b_u\) that does not depend on \(s\). For \(s=\pi\) the left side is \(\beta_u(0)=0\). This gives \(b_u=-2\sum_{m\ge1}(-1)^mG(m\,v(u))\) and the first formula of \eqref{eq:inv}. All series converge absolutely.

For \(s=0\) we get \(\beta_u(1)=4\sum_{m\text{ odd}}G(m\,v(u))\), with \(m\ge1\). Every \(K\ne0\) is \(\pm\gcd(K)v(u)\) for exactly one \(u\in\cU\). So \(\sum_u\beta_u(1)\) is twice the \(G\)-mass of the \(K\) with odd \(\gcd K\), and \(B(*)=1-\sum_u\beta_u(1)\) is the mass of the \(K\) with even \(\gcd K\) minus the mass of those with odd \(\gcd K\). Here \(\gcd(0,0)=0\) is even. The values of \(\beta_u\) on \([0,1]\) determine its coefficients. Finally \eqref{eq:invsum} is the first formula at \(s=2\lambda_u\), summed over \(u\).
\end{proof}

\begin{lemma}[Continuity]\label{lem:continuity}
Let \(B_n\) be probabilities on \(\cT_*\), and suppose that \(G_n=\cK B_n\) converges in \(\ell^1(\Z^2)\) to a probability \(G\). Then there is a unique probability \(B\) with \(G=\cK B\), and \(B_n\to B\) in total variation.
\end{lemma}

\begin{proof}
We have \(\EE S_r^2=r/2\) and \(\EE S_r^4=\frac1{16}(3(2r)^2-2(2r))\le3(r/2)^2\). By the Paley--Zygmund inequality \(\PP(S_r^2\ge r/4)\ge\frac14\cdot\frac13=\frac1{12}\). On this event \(|S_rv(u)|\ge\frac12\sqrt r\,|u|\). So by \eqref{eq:mixture}, for every \(R>0\),
\begin{equation}\label{eq:tight}
 B_n\bigl(\{(u,r):\sqrt r\,|u|\ge2R\}\bigr)\le12\,G_n(|K|\ge R).
\end{equation}
The right side is small uniformly in \(n\) if \(R\) is large, because \(G_n\) converges in \(\ell^1\). Only finitely many \((u,r)\) satisfy \(\sqrt r\,|u|<2R\). So the sequence \(B_n\) is tight on the countable set \(\cT_*\), and every subsequence has a further subsequence that converges in total variation to a probability \(B\). The map \(\cK\) does not increase the \(\ell^1\) norm, so \(\cK B=G\). By Lemma~\ref{lem:inversion} this determines \(B\). So the whole sequence converges.
\end{proof}

\paragraph{An exact formula for the partition function.} We take \(\lambda_u=\lambda\) for all \(u\) in \eqref{eq:invsum}, so that \(\cos^2\lambda=q/4\), and insert \eqref{eq:inv} and \eqref{eq:invsum} in \eqref{eq:ratio}. The term \(K=0\) in \eqref{eq:invsum} would be zero, so it can be added. With \(\Phi_q\) from \eqref{eq:const} we obtain, for all even \(N,M\ge4\),
\begin{equation}\label{eq:exact}
 \widehat Z_{N,M}=\sum_{K\in\Z^2}\Phi_q(\gcd K)\,Z_K(N,M).
\end{equation}
The first term of \(\Phi_q\) replaces the weight \(2\) of the essential loops by \(\sqrt q\). The second term \(\frac{q-1}2(-1)^{\gcd K}\) restores the additional factor \(q\) in type \(\Rt\).

\section{Proof of Theorems~\ref{thm:hom} and \ref{thm:Z}}\label{sec:proofs}

Let \(\Theta(t)=\sum_K\ee^{-\theta Q_t(K)}\) and \(G_t(K)=\ee^{-\theta Q_t(K)}/\Theta(t)\). By Theorem~A, \(\ee^{-fNM}Z_K(N,M)\to D(t)\ee^{-\theta Q_t(K)}\) in \(\ell^1(\Z^2)\).

\paragraph{The limit \eqref{eq:Zlimit}.} Since \(|\Phi_q|\le1+\frac{q-1}2\), formula \eqref{eq:exact} gives \(\ee^{-fNM}\widehat Z_{N,M}\to D(t)\cS_q(t)\), and the sum \(\cS_q(t)\) converges absolutely. We show that it is positive. We have \(\ee^{-fNM}Z_{6V}\to D(t)\Theta(t)>0\) and \(G_{N,M}\to G_t\) in \(\ell^1(\Z^2)\). By Lemma~\ref{lem:continuity} there is a probability \(B_t\) with \(\cK B_t=G_t\), and \(B_{N,M}\to B_t\) in total variation. The coefficients on the right side of \eqref{eq:ratio} are bounded, because \(q\le4\). So
\begin{equation}\label{eq:Slimit}
 \frac{\cS_q(t)}{\Theta(t)}=\lim\frac{\widehat Z_{N,M}}{Z_{6V}}=\frac{1+q}2B_t(*)+\sum_{(u,r)}\Bigl(\frac q4\Bigr)^rB_t(u,r)>0,
\end{equation}
because \(B_t\) is a probability and all coefficients are positive.

\paragraph{The case \(q=1\).} Here all \(2^{NM}\) sets \(\omega\) have weight one, so \(\widehat Z_{N,M}=2^{NM}\), and \(\exp[(\log2-f)NM]\) has a limit in \((0,\infty)\) as \(NM\to\infty\). This forces \(f=\log2\), and then the limit is \(1\). So \(\cZ_1(t)=1\) for all \(t>0\). A direct proof is in Section~\ref{sec:chars}, where we also prove \eqref{eq:Z23}. This completes the proof of Theorem~\ref{thm:Z}.

\paragraph{The law of the type.} By \eqref{eq:lawB}, \eqref{eq:Slimit} and \(B_{N,M}\to B_t\), the law of \(\type\) under \(\PP_{N,M}\) converges in total variation to
\begin{equation}\label{eq:PtB}
 P_t(\Rz)=\frac{\Theta(t)}{\cS_q(t)}\,\frac{B_t(*)}2,\qquad P_t(\Rt)=q\,P_t(\Rz),\qquad P_t(u,r)=\frac{\Theta(t)}{\cS_q(t)}\Bigl(\frac q4\Bigr)^rB_t(u,r).
\end{equation}
Its total mass is one by \eqref{eq:Slimit}. If \(|F(u,r)|\le a(4/q)^r\), then \(\EE_{\PP_{N,M}}[F(\type)]\) is \(Z_{6V}/\widehat Z_{N,M}\) times the integral over \(B_{N,M}\) of a bounded function that does not depend on \(N,M\). So it converges to \(\EE_{P_t}[F(\type)]\).

It remains to compute \(B_t\) by Lemma~\ref{lem:inversion} with \(G=G_t\). The second formula of \eqref{eq:inv} gives \eqref{eq:PR}. Since \(Q_t(v(u))=tu_2^2+u_1^2/t=E_t(u)\), we have \(G_t(m\,v(u))=z_u^{m^2}/\Theta(t)\). The first formula of \eqref{eq:inv} with \(s=2\lambda\) gives \eqref{eq:Pu}. For \eqref{eq:Pur} we use the Jacobi triple product
\begin{equation}\label{eq:jacobi}
 \sum_{m\in\Z}z^{m^2}\cos(ms)=\prod_{j\ge1}(1-z^{2j})\bigl(1+2z^{2j-1}\cos s+z^{4j-2}\bigr).
\end{equation}
Put \(x=\cos^2(s/2)\). Then \(\cos s=2x-1\), and the last factor is \((1-z^{2j-1})^2+4xz^{2j-1}\). We denote the product by \(J(z,x)\). For \(0<z<1\) it is an entire function of \(x\). By \eqref{eq:inv}, \(\Theta(t)\beta_u(x)=J(z_u,x)-J(z_u,0)\) for \(0\le x\le1\). So \(\Theta(t)B_t(u,r)=[x^r]J(z_u,x)\) for \(r\ge1\), and this is \eqref{eq:Pur}. The coefficients are positive, because each factor is a positive number plus a positive multiple of \(x\).

\paragraph{Positivity of \(P_t(\Rz)\).} By \eqref{eq:inv}, \(B_t(*)=2G_t(2\Z^2)-1\), because \(\gcd K\) is even if and only if \(K\in2\Z^2\). For \(a>0\) let
\begin{equation*}
 \rho(a)=\frac{\sum_k(-1)^k\ee^{-ak^2}}{\sum_k\ee^{-ak^2}}=\prod_{j\ge1}\Bigl(\frac{1-\ee^{-(2j-1)a}}{1+\ee^{-(2j-1)a}}\Bigr)^2\in(0,1),
\end{equation*}
by \eqref{eq:jacobi} at \(s=\pi\) and \(s=0\). This is a strictly increasing function of \(a\). The law on \(\Z\) proportional to \(\ee^{-ak^2}\) gives the even numbers the mass \(\frac{1+\rho(a)}2\), and \(G_t\) is the product of two such laws, with \(a=\theta t\) and \(a=\theta/t\). So \(B_t(*)=\frac12(1+\rho(\theta t))(1+\rho(\theta/t))-1\). By Poisson summation, with \(a'=\pi^2/(4a)\),
\begin{equation*}
 \frac{1+\rho(a)}2=\frac{\sum_k\ee^{-4ak^2}}{\sum_k\ee^{-ak^2}}=\frac12\cdot\frac{\sum_n\ee^{-a'n^2}}{\sum_n\ee^{-4a'n^2}}=\frac1{1+\rho(a')}.
\end{equation*}
So \((1+\rho(a))(1+\rho(\frac{\pi^2}{4a}))=2\). Since \(\theta>\frac\pi2\), we have \(\frac\theta t>\frac{\pi^2}{4\theta t}\). So \((1+\rho(\theta t))(1+\rho(\theta/t))>2\) and \(B_t(*)>0\). This completes the proof of Theorem~\ref{thm:hom}.

\paragraph{Large \(E_t(u)\).} We prove \eqref{eq:many} and \eqref{eq:perc}. By \eqref{eq:jacobi}, \(J(z,x)=1+2\sum_{m\ge1}z^{m^2}T_m(2x-1)\) with the Chebyshev polynomials \(T_m\). The leading coefficient of \(T_r(2x-1)\) is \(2^{r-1}2^r\). So \([x^r]J(z,x)=4^rz^{r^2}(1+O(z^{2r+1}))\) as \(z\to0\) for fixed \(r\), and \eqref{eq:many} follows from \eqref{eq:Pur}. For \(q=1\) we have \(\theta=\frac{2\pi}3\), and \(\cS_1(t)=1/D(t)\) by Theorem~\ref{thm:Z}. The identity \(\eta(\ii/t)=\sqrt t\,\eta(\ii t)\) gives \(D(t)=D(1/t)=\sqrt{\theta t/\pi}\;\ee^{\pi/(6t)}(1+o(1))\) as \(t\to0\). With \(E_t(1,0)=1/t\) this gives \eqref{eq:perc}.

\section{Proof of Theorem~\ref{thm:spec}}\label{sec:spec}

\paragraph{The trace.} The black faces in the \(y\)-th row of faces are those with \(x\equiv y\) modulo \(2\), so there are \(L=N/2\) of them. For even \(y\) let \(\sigma_j\) be the colour of the face \((2j,y)\), and for odd \(y\) that of \((2j+1,y)\). The \(N\) grid points between the rows \(y\) and \(y+1\) are the midpoints of the edges of \(\cB\) between these rows. For even \(y\) the face \((2j,y)\) is joined to \((2j+1,y+1)\) and \((2j-1,y+1)\). So the product of \(w\) over these edges is \(A(\sigma,\sigma')\), where \(\sigma\) is the row \(y\) and \(\sigma'\) the row \(y+1\). For odd \(y\) the face \((2j+1,y)\) is joined to \((2j,y+1)\) and \((2j+2,y+1)\), and the product is \(A(\sigma'',\sigma')\), where \(\sigma'\) is the row \(y\) and \(\sigma''\) the row \(y+1\). So two rows give \(AA^{\mathsf T}=\bT_N\). We expand \(w=1+\sqrt q\,\one_{a=b}\) over the edges. For even \(M\) this gives
\begin{equation}\label{eq:trace}
 \Tr\bT_N^{M/2}=\sum_\omega\sqrt q^{\,|\omega|}\,\#\{\text{colourings constant on the clusters of }\omega\}=Z^{FK}_{N,M}=q^{NM/4}\widehat Z_{N,M}.
\end{equation}

\paragraph{Rescaled eigenvalues.} Since \(\bT_N\) is positive semidefinite, we can define
\begin{equation}\label{eq:xj}
 x^{(N)}_j=f_PN^2-\frac N2\log\Lambda_j\in(-\infty,\infty],\qquad F_N(s)=\sum_j\ee^{-x_j^{(N)}s}\quad(s>0),
\end{equation}
with \(x_j^{(N)}=\infty\) and \(\ee^{-\infty}=0\) if \(\Lambda_j=0\). For even \(M\) we have \((\ee^{-2f_PN}\Lambda_j)^{M/2}=\ee^{-x_j^{(N)}M/N}\). By \eqref{eq:trace}, \(f_P=f+\frac14\log q\) and Theorem~\ref{thm:Z},
\begin{equation}\label{eq:FNlimit}
 F_N(M/N)=\ee^{-fNM}\widehat Z_{N,M}\longrightarrow\cZ_q(t)\qquad\text{if \(N,M\to\infty\) are even and }M/N\to t\in(0,\infty).
\end{equation}

\paragraph{All real arguments.} We claim that \(F_N(s)\to\cZ_q(s)\) for every real \(s>0\). Let \(M_1\) be the largest even integer with \(M_1/N\le s\), let \(M_0=M_1-2\) and \(M_2=M_1+2\), and \(s_i=M_i/N\). Then \(s_i\to s\), so \(F_N(s_i)\to\cZ_q(s)\) for \(i=0,1,2\) by \eqref{eq:FNlimit}. The function \(F_N\) is convex, and \(s_0<s_1\le s<s_2\). Convexity on \([s_1,s_2]\) gives \(F_N(s)\le\max(F_N(s_1),F_N(s_2))\). Convexity on \([s_0,s]\) gives
\begin{equation*}
 F_N(s)\ge F_N(s_1)-\frac{s-s_1}{s_1-s_0}\,\bigl|F_N(s_1)-F_N(s_0)\bigr|\ge F_N(s_1)-\bigl|F_N(s_1)-F_N(s_0)\bigr| .
\end{equation*}
Both bounds tend to \(\cZ_q(s)\).

\begin{lemma}\label{lem:laplace}
Let \(x_0^{(N)}\le x_1^{(N)}\le\cdots\) be finite lists of real numbers. Suppose that \(F_N(s)=\sum_j\ee^{-sx_j^{(N)}}\) converges to \(F(s)<\infty\) for every \(s>0\), and that \(F(s)=\sum_{j\ge0}\ee^{-sy_j}\) with \(y_0\le y_1\le\cdots\) and \(y_j\to\infty\). Then \(x_j^{(N)}\to y_j\) for every \(j\).
\end{lemma}

\begin{proof}
Let \(\mu_N=\sum_j\delta_{x_j^{(N)}}\) and \(\rho_N=\ee^{-x}\mu_N\). The masses of \(\rho_N\) are \(F_N(1)\to F(1)>0\), and for \(|\epsilon|<1\) we have \(\int\ee^{\epsilon x}\dd\rho_N=F_N(1-\epsilon)\to F(1-\epsilon)\). So exponential moments of both signs are bounded, and the sequence \(\rho_N\) is tight. Let \(\rho\) be a weak limit along a subsequence. Then \(\int\ee^{\epsilon x}\dd\rho=F(1-\epsilon)\) for \(|\epsilon|<1\), by uniform integrability. A finite measure on \(\R\) is determined by its moment generating function on an open interval around \(0\). So \(\rho=\sum_j\ee^{-y_j}\delta_{y_j}\), and \(\rho_N\to\rho\) weakly. For \(a\notin\{y_j\}\) the function \(\ee^x\one_{x\le a}\) is bounded, and it is continuous except at \(a\). So
\begin{equation*}
 \mu_N((-\infty,a])=\int\ee^x\one_{x\le a}\dd\rho_N\longrightarrow\#\{j:y_j\le a\}.
\end{equation*}
These are integers, so they are equal for large \(N\). Fix \(j\), and let \(\epsilon>0\) be such that \(y_j\pm\epsilon\) are not in the list. For large \(N\) the number of \(i\) with \(x_i^{(N)}\le y_j+\epsilon\) is at least \(j+1\), and the number of \(i\) with \(x_i^{(N)}\le y_j-\epsilon\) is at most \(j\). So \(y_j-\epsilon<x_j^{(N)}\le y_j+\epsilon\).
\end{proof}

\paragraph{End of the proof.} By \eqref{eq:expand} the lemma applies with \(y_j=2\pi(\Delta_j-\cc/12)\). The infinite \(x_j^{(N)}\) do not contribute to \(F_N\) and are left out. So \(x_j^{(N)}\to2\pi(\Delta_j-\cc/12)\) for every \(j\), and
\begin{equation*}
 \log\Lambda_j=2f_PN-\frac2Nx_j^{(N)}=2f_PN-\frac{4\pi}N\Bigl(\Delta_j-\frac\cc{12}\Bigr)+o\Bigl(\frac1N\Bigr).
\end{equation*}
This proves Theorem~\ref{thm:spec}, up to the formulas \eqref{eq:Z23} for \(\cZ_2\) and \(\cZ_3\), which are proved in Section~\ref{sec:chars}. \qed

\section{The character identities}\label{sec:chars}

In this section we compute \(\cZ_q\) for \(q=1,2,3\). The formulas for \(q=2,3\) are known \cite{DFSZ,Cardy}. The computation below also gives the twisted versions that we need in Section~\ref{sec:charges}.

\paragraph{Notation.} Let \((p,p')=(2,3),(3,4),(5,6)\) for \(q=1,2,3\). In all three cases \(p'=p+1\), \(\lambda=\pi/p'\) and \(\theta=\pi p/p'\), because \(4\cos^2\frac\pi3=1\), \(4\cos^2\frac\pi4=2\) and \(4\cos^2\frac\pi6=3\). Let \(n_*=2pp'\) and \(\hq=\ee^{-2\pi t}\). For \(x\in\Z/n_*\Z\) let
\begin{equation}\label{eq:vt}
 \vt_x=\frac1{\eta(\ii t)}\sum_{j\in\Z}\hq^{\,(x+n_*j)^2/(4pp')},\qquad \vt_{-x}=\vt_x .
\end{equation}
By \eqref{eq:char}, with \(\chi_{r,s}=\chi_{h_{r,s}}\),
\begin{equation}\label{eq:chivt}
 \chi_{r,s}=\vt_{p'r-ps}-\vt_{p'r+ps},\qquad 1\le r<p,\quad 1\le s<p'.
\end{equation}
Let \(\nu\in\Z/n_*\Z\) be the element with \(\nu\equiv-1\) modulo \(2p\) and \(\nu\equiv1\) modulo \(2p'\). It exists because \(\gcd(2p,2p')=2\), and it is \(7,17,49\) in the three cases. It is odd and \(\nu^2=1\). For integers \(r,s\) we have \(\nu p'r\equiv-p'r\) and \(\nu ps\equiv ps\) modulo \(n_*\), because \((\nu+1)p'r\) is a multiple of \(2p\cdot p'\) and \((\nu-1)ps\) is a multiple of \(2p'\cdot p\). Put \(\xi_x=\vt_x-\vt_{\nu x}\). Then
\begin{equation}\label{eq:xi}
 \xi_{p'r-ps}=\chi_{r,s},\qquad \xi_{p'r+ps}=-\chi_{r,s},\qquad \xi_{-x}=\xi_x,\qquad \xi_{\nu x}=-\xi_x .
\end{equation}

\begin{lemma}\label{lem:theta}
For \(a,b\ge1\) let \(S(a,b)=D(t)\sum_{K\in a\Z\times b\Z}\ee^{-\theta Q_t(K)}\). If \(a\) and \(b\) divide \(p'\), then
\begin{equation*}
 S(a,b)=\frac1b\sum_{(x,y)\in\Gamma(a,b)}\vt_x\vt_y,\qquad \Gamma(a,b)=\Bigl\{(x,y)\in(\Z/n_*\Z)^2:\ x+y\in2pa\,\Z,\ x-y\in\tfrac{2p'}b\Z\Bigr\}.
\end{equation*}
\end{lemma}

\begin{proof}
Poisson summation in the second variable gives \(\sum_m\ee^{-\theta b^2m^2/t}=\sqrt{\pi t/(\theta b^2)}\,\sum_n\ee^{-\pi^2tn^2/(\theta b^2)}\). With \(D(t)=\sqrt{\theta/(\pi t)}\,\eta^{-2}\) and \(\theta=\pi p/p'\) we get
\begin{equation*}
 S(a,b)=\frac1{b\,\eta^2}\sum_{k,n\in\Z}\exp\Bigl[-\pi t\Bigl(\frac{pa^2}{p'}k^2+\frac{p'}{pb^2}n^2\Bigr)\Bigr].
\end{equation*}
Put \(X=pak+\frac{p'}bn\) and \(Y=pak-\frac{p'}bn\). These are integers, and \(\frac{X^2+Y^2}{4pp'}=\frac12\bigl(\frac{pa^2}{p'}k^2+\frac{p'}{pb^2}n^2\bigr)\). So the summand is \(\hq^{\,(X^2+Y^2)/(4pp')}\). The map \((k,n)\mapsto(X,Y)\) is a bijection onto the set of \((X,Y)\in\Z^2\) with \(X+Y\in2pa\Z\) and \(X-Y\in\frac{2p'}b\Z\). This set is invariant under translations by \(n_*\) in each coordinate, because \(2pa\) and \(2p'/b\) divide \(n_*=2pp'\). We sum over residue classes. All series converge absolutely.
\end{proof}

In what follows \(\sum_{\ev}\) and \(\sum_{\od}\) are sums over the even and the odd residues \(x\) modulo \(n_*\), and \(\sum_x\) is the sum over all residues. We write \(\cZ_q\) as a combination of the sums \(S(a,b)\) and use Lemma~\ref{lem:theta}. For given \(x\) we solve the two congruences in \(\Gamma(a,b)\) for \(y\). In the tables \(x\equiv y\,(n)\) means congruence modulo \(n\).

\subsection{\texorpdfstring{\(q=1\), \(n_*=12\), \(\nu=7\)}{q=1}}

Here \(\Phi_1(n)=\cos\frac{2\pi n}3=-\frac12+\frac32\one_{3|n}\), so \(\cZ_1=-\frac12S(1,1)+\frac32S(3,3)\). In \(\Gamma(1,1)\) we have \(x+y\in4\Z\) and \(x-y\in6\Z\), so \(y=\nu x\). In \(\Gamma(3,3)\) we have \(x+y\in12\Z\) and \(x-y\in2\Z\), so \(y=-x\). Hence \(\cZ_1=\frac12\sum_x\vt_x(\vt_x-\vt_{\nu x})=\frac14\sum_x\xi_x^2\), where the last step averages over \(x\) and \(\nu x\). If \(2|x\) or \(3|x\), then \(7x\equiv\pm x\) and \(\xi_x=0\). For \(x=1,5,7,11\) we have \(\xi_x=\pm\chi_{1,1}\). So \(\cZ_1=\chi_{1,1}^2\), and \(\chi_{1,1}=1\) by Euler's pentagonal number theorem.

\subsection{\texorpdfstring{\(q=2\), \(n_*=24\), \(\nu=17\)}{q=2}}\label{ssec:q2}

Here \(\Phi_2(n)=\cos\frac{\pi n}2+\frac12(-1)^n=-\frac12+2\cdot\one_{4|n}\), so \(\cZ_2=-\frac12S(1,1)+2S(4,4)\). The sets \(\Gamma(a,b)\) are given by \(x+y\in6a\Z\) and \(x-y\in\frac8b\Z\).
\begin{center}\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}llll@{}}
\toprule
\((a,b)\)&conditions&solution&\(S(a,b)\)\\
\midrule
\((1,1)\)&\(y\equiv-x\,(6)\), \(y\equiv x\,(8)\)&\(y=\nu x\) for all \(x\)&\(\sum_x\vt_x\vt_{\nu x}\)\\
\((2,1)\)&\(y\equiv-x\,(12)\), \(y\equiv x\,(8)\)&\(x\) even, \(y=\nu x\)&\(\sum_{\ev}\vt_x\vt_{\nu x}\)\\
\((4,2)\)&\(y=-x\), \(2x\equiv0\,(4)\)&\(x\) even, \(y=-x\)&\(\frac12\sum_{\ev}\vt_x^2\)\\
\((4,4)\)&\(y=-x\), \(2x\equiv0\,(2)\)&\(y=-x\) for all \(x\)&\(\frac14\sum_x\vt_x^2\)\\
\bottomrule
\end{tabular}
\end{center}
In the row \((2,1)\) the two congruences are compatible modulo \(4\) only if \(x\) is even, and for even \(x\) we have \(18x\equiv0\) modulo \(12\). So
\begin{equation*}
 \cZ_2=\frac12\sum_x\vt_x(\vt_x-\vt_{\nu x})=\frac14\sum_x\xi_x^2 .
\end{equation*}
We have \(\xi_x=0\) if \(3|x\) or \(4|x\), because \(17\cdot3\equiv3\) and \(17\cdot4\equiv-4\). The other \(12\) residues form three orbits under multiplication by \(\pm1\) and \(\pm\nu\), namely \(\{1,7,17,23\}\), \(\{5,11,13,19\}\) and \(\{2,10,14,22\}\). With \(h=(x^2-1)/48\) they belong to \(h=0,\frac12,\frac1{16}\). Indeed \(1=4-3\), \(5=8-3\) and \(-2=4-6\), so \(\xi_x\) is \(\pm\chi_0\), \(\pm\chi_{1/2}\) and \(\pm\chi_{1/16}\) on them. This gives the formula for \(\cZ_2\) in \eqref{eq:Z23}.

\subsection{\texorpdfstring{\(q=3\), \(n_*=60\), \(\nu=49\)}{q=3}}\label{ssec:q3}

The values of \(\Phi_3(n)=\cos\frac{\pi n}3+(-1)^n\) for \(n=0,\dots,5\) are \(2,-\frac12,\frac12,-2,\frac12,-\frac12\). So \(\Phi_3(n)=-\frac12+\one_{2|n}-\frac32\one_{3|n}+3\cdot\one_{6|n}\) and
\begin{equation*}
 \cZ_3=-\tfrac12S(1,1)+S(2,2)-\tfrac32S(3,3)+3S(6,6).
\end{equation*}
The sets \(\Gamma(a,b)\) are given by \(x+y\in10a\Z\) and \(x-y\in\frac{12}b\Z\).
\begin{center}\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}llll@{}}
\toprule
\((a,b)\)&conditions&solution&\(S(a,b)\)\\
\midrule
\((1,1)\)&\(y\equiv-x\,(10)\), \(y\equiv x\,(12)\)&\(y=\nu x\)&\(\sum_x\vt_x\vt_{\nu x}\)\\
\((2,1)\)&\(y\equiv-x\,(20)\), \(y\equiv x\,(12)\)&\(x\) even, \(y=\nu x\)&\(\sum_{\ev}\vt_x\vt_{\nu x}\)\\
\((2,2)\)&\(y\equiv-x\,(20)\), \(y\equiv x\,(6)\)&\(x\) even: \(y=\nu x\)&\(\frac12\bigl[\sum_{\ev}\vt_x\vt_{\nu x}+\sum_{\od}\vt_x\vt_{\nu x+30}\bigr]\)\\
&&\(x\) odd: \(y=\nu x+30\)&\\
\((3,3)\)&\(y\equiv-x\,(30)\), \(y\equiv x\,(4)\)&\(x\) even: \(y=-x\)&\(\frac13\bigl[\sum_{\ev}\vt_x^2+\sum_{\od}\vt_x\vt_{x+30}\bigr]\)\\
&&\(x\) odd: \(y=-x+30\)&\\
\((3,1)\)&\(y\equiv-x\,(30)\), \(y\equiv x\,(12)\)&\(6|x\): \(y=-x\)&\(\sum_{6|x}\vt_x^2+\sum_{x\equiv3(6)}\vt_x\vt_{x+30}\)\\
&&\(x\equiv3\,(6)\): \(y=-x+30\)&\\
\((6,2)\)&\(y=-x\), \(2x\equiv0\,(6)\)&\(3|x\)&\(\frac12\sum_{3|x}\vt_x^2\)\\
\((6,3)\)&\(y=-x\), \(2x\equiv0\,(4)\)&\(x\) even&\(\frac13\sum_{\ev}\vt_x^2\)\\
\((6,6)\)&\(y=-x\), \(2x\equiv0\,(2)\)&all \(x\)&\(\frac16\sum_x\vt_x^2\)\\
\bottomrule
\end{tabular}
\end{center}
In each row the two moduli have the least common multiple \(60\), so \(y\) is unique if it exists. Since \(\nu x\equiv9x\) modulo \(20\), the number \(\nu x+x\equiv10x\) is \(0\) modulo \(20\) for even \(x\) and \(10\) for odd \(x\). We also used \(\vt_{-x+30}=\vt_{x-30}=\vt_{x+30}\). The rows \((1,1),(2,2),(3,3),(6,6)\) give
\begin{equation*}
 \cZ_3=\frac12\sum_{\od}\vt_x\bigl(\vt_x-\vt_{x+30}-\vt_{\nu x}+\vt_{\nu x+30}\bigr)=\frac12\sum_{\od}\vt_x\,\xi^-_x,\qquad \xi^-_x=\xi_x-\xi_{x+30},
\end{equation*}
because \(\nu(x+30)\equiv\nu x+30\) modulo \(60\). The maps \(x\mapsto\nu x\) and \(x\mapsto x+30\) commute, they preserve the odd residues, and they change the sign of \(\xi^-_x\). We average over the group of order four that they generate and obtain
\begin{equation*}
 \cZ_3=\frac18\sum_{\od}(\xi^-_x)^2 .
\end{equation*}
For \(x=6r-5s\) with odd \(s\) we have \(x+30=6r+5(6-s)\), so \(\xi^-_x=\chi_{r,s}+\chi_{r,6-s}\) by \eqref{eq:xi}. If \(5|x\), then \(\nu x=x\) and \(\xi^-_x=0\). The other \(24\) odd residues form orbits under \(x\mapsto-x\), \(x\mapsto\nu x\) and \(x\mapsto x+30\), and \((\xi_x^-)^2\) is constant on each orbit.
\begin{center}\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
orbit&representative&\((\xi^-_x)^2\)\\
\midrule
\(1,11,19,29,31,41,49,59\)&\(1=6-5\)&\((\chi_{1,1}+\chi_{1,5})^2=(\chi_0+\chi_3)^2\)\\
\(7,13,17,23,37,43,47,53\)&\(7=12-5\)&\((\chi_{2,1}+\chi_{2,5})^2=(\chi_{2/5}+\chi_{7/5})^2\)\\
\(3,27,33,57\)&\(-3=12-15\)&\((2\chi_{2,3})^2=4\chi_{1/15}^2\)\\
\(9,21,39,51\)&\(-9=6-15\)&\((2\chi_{1,3})^2=4\chi_{2/3}^2\)\\
\bottomrule
\end{tabular}
\end{center}
The weights are \(h_{r,s}=((6r-5s)^2-1)/120\). So \(h_{1,1}=0\), \(h_{1,5}=3\), \(h_{2,1}=\frac25\), \(h_{2,5}=\frac75\), \(h_{2,3}=\frac1{15}\) and \(h_{1,3}=\frac23\). This gives the formula for \(\cZ_3\) in \eqref{eq:Z23} and completes the proofs of Theorems~\ref{thm:spec} and \ref{thm:Z}. \qed

\paragraph{The first exponents.} The first coefficients in \eqref{eq:char} are
\begin{align*}
 q=2:&\quad d_0=(1,0,1,\dots),\quad d_{1/2}=(1,1,\dots),\quad d_{1/16}=(1,1,1,\dots);\\
 q=3:&\quad d_0=(1,0,1,\dots),\quad d_{2/5}=(1,1,1,\dots),\quad d_{7/5}=(1,1,\dots),\\
 &\quad d_{1/15}=(1,1,2,\dots),\quad d_{2/3}=(1,1,\dots).
\end{align*}
With \(\chi_h\chi_{h'}=\sum_{n,n'}d_h(n)d_{h'}(n')\hq^{\,h+h'+n+n'-\cc/12}\) this gives the list \eqref{eq:first}. In particular \(\Delta_0=0\) is simple.

\section{Colour charges}\label{sec:charges}

In this section \(q\in\{2,3\}\), and we prove Theorem~\ref{thm:charge}. For \(g\in S_q\) let \((P_g\psi)(\sigma)=\psi(g^{-1}\circ\sigma)\) for functions \(\psi\) of the rows. The weight \(w\) in \eqref{eq:A} is invariant under \(g\), so \(P_g\) commutes with \(A\), \(A^{\mathsf T}\) and \(\bT_N\). Let \(\varphi_j=\varphi_j(g)\) be the number of colours that are fixed by \(g^j\). Then \(\varphi_{-j}=\varphi_j\).

\begin{lemma}\label{lem:twist}
For even \(N,M\ge4\) and \(g\in S_q\)
\begin{equation}\label{eq:twist}
 \Tr\bigl(P_g\bT_N^{M/2}\bigr)=q^{NM/4}\sum_\omega\sqrt q^{\,\ell(\omega)}\cdot
 \begin{cases}1&\text{if }\type(\omega)=\Rz,\\ \varphi_1&\text{if }\type(\omega)=\Rt,\\ (\varphi_{u_2}/q)^r&\text{if }\type(\omega)=(u,r).\end{cases}
\end{equation}
\end{lemma}

\begin{proof}
We have \(\Tr(P_g\bT_N^{M/2})=\sum_\sigma\bT_N^{M/2}(g^{-1}\sigma,\sigma)\). This is the sum, over the colourings \(\sigma\) of the lift of \(\cB\) to the plane that satisfy \(\sigma(x+(N,0))=\sigma(x)\) and \(\sigma(x+(0,M))=g\,\sigma(x)\), of the product of \(w\) over the edges of \(\cB\). This product is well defined, because \(w\) is invariant under \(g\). We expand \(w=1+\sqrt q\,\one_{a=b}\). For given \(\omega\) the colouring has to be constant along the lifts of the open edges. Let \(\cC\) be a cluster and let \(\widetilde{\cC}\) be one component of its lift. The translations that preserve \(\widetilde{\cC}\) are those by \((Nw_1,Mw_2)\) with \(w\in H(\cC)\). So the colour \(a\) on \(\widetilde{\cC}\) has to satisfy \(g^{w_2}a=a\) for all \(w\in H(\cC)\), and then it determines \(\sigma\) on the whole lift of \(\cC\). The number of choices is \(q\) if \(H(\cC)=0\), \(\varphi_{u_2}\) if \(H(\cC)=\Z u\), and \(\varphi_1\) if \(H(\cC)=\Z^2\). So the coefficient of \(\sqrt q^{\,|\omega|}\) is \(q^{C(\omega)}\) times \(1\), \((\varphi_{u_2}/q)^r\) or \(\varphi_1/q\) in the three cases. By Lemma~\ref{lem:topology}(b), \(\sqrt q^{\,|\omega|}q^{C(\omega)}=q^{NM/4}\sqrt q^{\,\ell(\omega)}q^{\gamma(\omega)}\), and \(q^{\gamma(\omega)}=q\) in type \(\Rt\).
\end{proof}

\paragraph{The limit.} By Lemma~\ref{lem:twist}, \eqref{eq:B} and Lemma~\ref{lem:topology}(d),
\begin{equation*}
 \frac{q^{-NM/4}\Tr(P_g\bT_N^{M/2})}{Z_{6V}}=\frac{1+\varphi_1}2B_{N,M}(*)+\sum_{(u,r)}\Bigl(\frac{\varphi_{u_2}}4\Bigr)^rB_{N,M}(u,r).
\end{equation*}
The coefficients are bounded, because \(0\le\varphi_j\le q\le3\). We use Theorem~A, the convergence \(B_{N,M}\to B_t\) and \(f_P=f+\frac14\log q\). If \(M/N\to t\), then \(\ee^{-f_PNM}\Tr(P_g\bT_N^{M/2})\) converges to
\begin{equation}\label{eq:Zg}
 \cZ_q^g(t)=D(t)\Theta(t)\Bigl[\frac{1+\varphi_1}2B_t(*)+\sum_{(u,r)}\Bigl(\frac{\varphi_{u_2}}4\Bigr)^rB_t(u,r)\Bigr]=D(t)\sum_{K\in\Z^2}W_g(K)\,\ee^{-\theta Q_t(K)} .
\end{equation}
Here we applied Lemma~\ref{lem:inversion} to \(G_t=\cK B_t\) with \(\cos^2\lambda_u=\varphi_{u_2}/4\). For \(K=\pm n\,v(u)\) with \(n=\gcd K\ge1\) we have \(|u_2|=|K_1|/n\), where \(K_1\) is the first coordinate of \(K\). So the weights are \(W_g(0)=\frac{1+\varphi_1}2\) and, for \(K\ne0\),
\begin{equation}\label{eq:Wg}
 W_g(K)=\frac{\varphi_1-1}2(-1)^n+\cos(2\lambda_Kn),\qquad 4\cos^2\lambda_K=\varphi_{K_1/n},\quad \lambda_K\in[0,\tfrac\pi2].
\end{equation}
For \(g=1\) this is \(\Phi_q(\gcd K)\). We compute \(\cZ_q^g\) for the other conjugacy classes.

\paragraph{\(q=2\), \(g\) the exchange of the two colours.} Here \(\varphi_1=0\), and \(\varphi_j\) is \(2\) for even \(j\) and \(0\) for odd \(j\). So \(\lambda_K\) is \(\frac\pi4\) or \(\frac\pi2\), and \(W_g(K)=\cos\frac{\pi n}2-\frac12(-1)^n\) if \(K_1/n\) is even and \(W_g(K)=\frac12(-1)^n\) if \(K_1/n\) is odd. Write \(K=(K_1,K_2)\).
\begin{itemize}\setlength{\itemsep}{0pt}
\item If \(K_1\) is odd, then \(n\) and \(K_1/n\) are odd and \(W_g=-\frac12\).
\item If \(K_1\) is even and \(K_2\) is odd, then \(n\) is odd, \(K_1/n\) is even and \(W_g=\frac12\).
\item If \(K_1\equiv2\) modulo \(4\) and \(K_2\) is even, then \(n\equiv2\) modulo \(4\), \(K_1/n\) is odd and \(W_g=\frac12\).
\item If \(K_1\equiv0\) and \(K_2\equiv2\) modulo \(4\), then \(n\equiv2\) modulo \(4\), \(K_1/n\) is even and \(W_g=-1-\frac12=-\frac32\).
\item If \(4\) divides \(K_1\) and \(K_2\), then \(W_g=\frac12\), also for \(K=0\).
\end{itemize}
So \(W_g(K)=-\frac12+\one_{2|K_1}-2\cdot\one_{4|K_1,\,2|K_2}+2\cdot\one_{4|K_1,\,4|K_2}\), and the table in Section~\ref{ssec:q2} gives
\begin{align*}
 \cZ_2^g&=-\tfrac12S(1,1)+S(2,1)-2S(4,2)+2S(4,4)=\frac12\sum_{\od}\vt_x\xi_x-\frac12\sum_{\ev}\vt_x\xi_x\\
 &=\frac14\Bigl(\sum_{\od}-\sum_{\ev}\Bigr)\xi_x^2=\chi_0^2+\chi_{1/2}^2-\chi_{1/16}^2,
\end{align*}
because \(\chi_0\) and \(\chi_{1/2}\) belong to odd residues and \(\chi_{1/16}\) to even ones.

\paragraph{\(q=3\), \(g\) a cycle of length three.} Here \(\varphi_1=0\), and \(\varphi_j\) is \(3\) if \(3|j\) and \(0\) otherwise. So \(\lambda_K\) is \(\frac\pi6\) or \(\frac\pi2\). If \(3\nmid K_1/n\), then \(W_g=\frac12(-1)^n\). If \(3|K_1/n\), then \(W_g=\cos\frac{\pi n}3-\frac12(-1)^n\). Since \(\cos\frac{\pi n}3=(-1)^n\cos\frac{2\pi n}3\), this is \(\frac12(-1)^n\) for \(3|n\) and \(-(-1)^n\) for \(3\nmid n\). The case \(3|K_1/n\), \(3\nmid n\) occurs exactly if \(3|K_1\) and \(3\nmid K_2\). With \(W_g(0)=\frac12\) we get
\begin{equation*}
 W_g(K)=(-1)^n\bigl[\tfrac12-\tfrac32\one_{3|K_1}+\tfrac32\one_{3|K_1,\,3|K_2}\bigr],\qquad \Phi_3(n)=(-1)^n\bigl[\tfrac12+\tfrac32\one_{3|n}\bigr].
\end{equation*}
So \(\Phi_3(\gcd K)-W_g(K)=\frac32(-1)^n\one_{3|K_1}\). Here \((-1)^n=2\cdot\one_{2|K_1,\,2|K_2}-1\), and the table in Section~\ref{ssec:q3} gives
\begin{equation*}
 \cZ_3-\cZ_3^g=\tfrac32\bigl[2S(6,2)-S(3,1)\bigr]=\frac32\sum_{x\equiv3(6)}\vt_x(\vt_x-\vt_{x+30})=\frac34\sum_{x\equiv3(6)}(\vt_x-\vt_{x+30})^2 .
\end{equation*}
The residues \(x\equiv3\) modulo \(6\) are \(15,45\), for which \(\vt_x=\vt_{x+30}\), and \(\pm3,\pm27,\pm9,\pm21\). For the latter \(x+30\equiv\pm\nu x\), because \(3\nu\equiv27\equiv-33\) and \(9\nu\equiv21\equiv-39\) modulo \(60\). So \((\vt_x-\vt_{x+30})^2=\xi_x^2\). This is \(\chi_{1/15}^2\) for \(\pm3,\pm27\) and \(\chi_{2/3}^2\) for \(\pm9,\pm21\). Hence
\begin{equation*}
 \cZ_3-\cZ_3^g=3\bigl(\chi_{1/15}^2+\chi_{2/3}^2\bigr).
\end{equation*}

\paragraph{\(q=3\), \(g\) a transposition.} Here \(\varphi_1=1\), and \(\varphi_j\) is \(3\) for even \(j\) and \(1\) for odd \(j\). So \(\lambda_K\) is \(\frac\pi6\) or \(\frac\pi3\), \(W_g(K)=\cos(2\lambda_Kn)\) for \(K\ne0\), and \(W_g(0)=1\). This is \(\cos\frac{\pi n}3=(-1)^n\cos\frac{2\pi n}3\) for even \(K_1/n\) and \(\cos\frac{2\pi n}3\) for odd \(K_1/n\). The sign is \(-1\) exactly if \(n\) is odd and \(K_1/n\) is even, that is, if \(K_1\) is even and \(K_2\) is odd. So
\begin{align*}
 W_g(K)&=\bigl(1-2\cdot\one_{2|K_1}+2\cdot\one_{2|K_1,\,2|K_2}\bigr)\bigl(-\tfrac12+\tfrac32\one_{3|K_1,\,3|K_2}\bigr),\\
 \cZ_3^g&=-\tfrac12\bigl[S(1,1)-2S(2,1)+2S(2,2)\bigr]+\tfrac32\bigl[S(3,3)-2S(6,3)+2S(6,6)\bigr].
\end{align*}
By the table the first bracket is \(\sum_{\od}\vt_x(\vt_{\nu x}+\vt_{\nu x+30})\), and \(\frac32\) times the second bracket is \(\frac12\sum_{\od}\vt_x(\vt_x+\vt_{x+30})\). Let \(\xi^+_x=\xi_x+\xi_{x+30}\). It changes its sign under \(x\mapsto\nu x\) and is invariant under \(x\mapsto x+30\). So
\begin{equation*}
 \cZ_3^g=\frac12\sum_{\od}\vt_x\,\xi^+_x=\frac18\sum_{\od}(\xi^+_x)^2,\qquad \xi^+_{6r-5s}=\chi_{r,s}-\chi_{r,6-s}\quad(s\text{ odd}).
\end{equation*}
This is zero for \(s=3\) and for \(5|x\). The two orbits of size \(8\) in Section~\ref{ssec:q3} give
\begin{equation*}
 \cZ_3^g=(\chi_0-\chi_3)^2+(\chi_{2/5}-\chi_{7/5})^2 .
\end{equation*}

\paragraph{End of the proof of Theorem~\ref{thm:charge}.} Let \(\pi\) be an irreducible representation of \(S_q\) with character \(\mathrm{ch}_\pi\), which is real. Then \(\frac1{q!}\sum_g\mathrm{ch}_\pi(g)\Tr(P_g\bT_N^{M/2})=\sum_j(\Lambda_j^\pi)^{M/2}\). Multiplied by \(\ee^{-f_PNM}\), this converges to \(\cZ_q^\pi=\frac1{q!}\sum_g\mathrm{ch}_\pi(g)\,\cZ_q^g\). For \(q=2\) this is \(\frac12(\cZ_2\pm\cZ_2^g)\), which gives the first line of \eqref{eq:charges}. For \(q=3\) let
\begin{equation*}
 \alpha=(\chi_0+\chi_3)^2+(\chi_{2/5}+\chi_{7/5})^2,\quad \alpha'=(\chi_0-\chi_3)^2+(\chi_{2/5}-\chi_{7/5})^2,\quad \beta=\chi_{1/15}^2+\chi_{2/3}^2 .
\end{equation*}
The value of \(\cZ_3^g\) is \(\alpha+2\beta\) for the identity, \(\alpha'\) for the three transpositions and \(\alpha-\beta\) for the two cycles of length three. So
\begin{align*}
 \cZ_3^{\triv}&=\tfrac16\bigl(\alpha+2\beta+3\alpha'+2(\alpha-\beta)\bigr)=\tfrac{\alpha+\alpha'}2,\\
 \cZ_3^{\sign}&=\tfrac16\bigl(\alpha+2\beta-3\alpha'+2(\alpha-\beta)\bigr)=\tfrac{\alpha-\alpha'}2,\\
 \cZ_3^{\std}&=\tfrac16\bigl(2(\alpha+2\beta)-2(\alpha-\beta)\bigr)=\beta .
\end{align*}
This is the second line of \eqref{eq:charges}. All these functions have expansions \eqref{eq:expand} with nonnegative integer multiplicities. The restriction of \(\bT_N\) to the multiplicity space of \(\pi\) is again positive semidefinite, so the functions \(\sum_j\exp[-s(f_PN^2-\frac N2\log\Lambda_j^\pi)]\) are convex in \(s\). The argument of Section~\ref{sec:spec}, first for all real \(s\) and then with Lemma~\ref{lem:laplace}, applies without change. \qed

\section{Small systems}\label{sec:numerics}

The computations in this section are not used in the proofs. The programs are part of the source files of this paper.

\paragraph{The spectrum for \(q=3\).} We computed the leading eigenvalues of \(\bT_N\) numerically for rings of \(L=N/2\le12\) spins, separately for each colour charge and each momentum \(2\pi s/L\) of the translation of a row. Theorems~\ref{thm:spec} and \ref{thm:charge} say nothing about momenta. We use them only to match the levels: in conformal field theory the momentum of a level from \(\chi_h\chi_{h'}\) is given by its spin \(s=h+n-h'-n'\). Table~\ref{tab:levels} lists all levels with \(0<\Delta\le3\). The levels with spins \(s\) and \(-s\) are exchanged by the reflection of the ring. For \(L=6\) and \(s=\pm3\) both have the same momentum \(\pi\), and they are equal for another reason. Let \(\mathsf V\) be the translation of a row by one spin. The matrix \(A\) commutes with \(\mathsf V\), and \(A^{\mathsf T}\) is the product of \(A\) and \(\mathsf V\) or \(\mathsf V^{-1}\), so \(\bT_N=-A^2\) on the space \(\mathsf V=-1\). The matrix \(A\) also commutes with the colour permutations, so it acts on the multiplicity space of each charge. On a real eigenspace of \(\bT_N\) there, with \(\mathsf V=-1\) and eigenvalue \(\Lambda>0\), the real matrix \(A\) satisfies \(A^2=-\Lambda\), so the dimension is even.

The two levels at \(\frac{14}5\) with charge \(\sign\) and spin \(0\) are also equal at finite size, by duality. Let \(\mathsf D(\sigma,\tau)=\exp\bigl[\frac{2\pi\ii}3\sum_j\sigma_j(\tau_j-\tau_{j+1})\bigr]\) with colours read modulo \(3\), let \(\mathsf J\) be the reflection \(\sigma_j\mapsto\sigma_{-j}\), and let \(\mathsf C\) be the exchange \(\sigma\mapsto-\sigma\). We have \(w(a,b)=W(a-b)\) with an even function \(W\) on \(\Z/3\Z\) that satisfies \(\sum_x\ee^{2\pi\ii kx/3}W(x)=\sqrt3\,W(k)\). If one inserts this Fourier expansion for the factors \(w\) in \(\mathsf DA\) and sums over the row in the middle, the result is \(A\mathsf D\). So \(\mathsf D\) commutes with \(A\). It also commutes with \(\mathsf V\) and with the colour permutations, and hence with \(\bT_N\). A relabelling shows that \(\mathsf J\mathsf D\mathsf J\) is the product of \(\mathsf C\), \(\mathsf D\) and \(\mathsf V\) or \(\mathsf V^{-1}\). For charge \(\sign\) and momentum \(0\) we have \(\mathsf C=-1\) and \(\mathsf V=1\), so there \(\mathsf D\) anticommutes with \(\mathsf J\). It is also invertible there. Indeed \(\mathsf D\) is a Fourier transform in the differences \(\tau_j-\tau_{j+1}\), so its kernel consists of the functions whose sum over the shifts \(\tau\mapsto\tau+a\) is zero, and functions of charge \(\sign\) are invariant under these shifts. So \(\mathsf D\) exchanges the even and the odd eigenvectors under \(\mathsf J\), and every eigenvalue of \(\bT_N\) in this sector has even multiplicity.

\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lccccccccr@{}}
\toprule
charge&\(\Delta\)&spin&mult.&\(L=6\)&\(L=8\)&\(L=10\)&\(L=12\)&\multicolumn{2}{c}{\(L=12\) minus \(\Delta\)}\\
\midrule
\(\triv\) & \(4/5\) & \(0\) & 1 & 0.860 & 0.847 & 0.838 & 0.833 & &\(+0.033\) \\
 & \(9/5\) & \(\pm1\) & 2 & 2.049 & 1.953 & 1.910 & 1.886 & &\(+0.086\) \\
 & \(2\) & \(\pm2\) & 2 & 2.201 & 2.105 & 2.065 & 2.044 & &\(+0.044\) \\
 & \(14/5\) & \(0\) & 1 & 2.944 & 2.900 & 2.878 & 2.866 & &\(+0.066\) \\
 & \(14/5\) & \(0\) & 1 & 3.264 & 3.077 & 2.995 & 2.951 & &\(+0.151\) \\
 & \(14/5\) & \(\pm2\) & 2 & 4.150 & 3.379 & 3.152 & 3.046 & &\(+0.246\) \\
 & \(3\) & \(\pm3\) & 2 & 4.270 & 3.573 & 3.324 & 3.212 & &\(+0.212\) \\
\addlinespace[3pt]
\(\sign\) & \(9/5\) & \(\pm1\) & 2 & 1.758 & 1.754 & 1.756 & 1.759 & &\(-0.041\) \\
 & \(14/5\) & \(0\) & 2 & 2.757 & 2.736 & 2.733 & 2.735 & &\(-0.065\) \\
 & \(14/5\) & \(\pm2\) & 2 & 3.214 & 2.962 & 2.876 & 2.837 & &\(+0.037\) \\
 & \(3\) & \(\pm3\) & 2 & 3.415 & 3.208 & 3.128 & 3.087 & &\(+0.087\) \\
\addlinespace[3pt]
\(\std\) & \(2/15\) & \(0\) & 2 & 0.134 & 0.134 & 0.134 & 0.134 & &\(+0.001\) \\
 & \(17/15\) & \(\pm1\) & 4 & 1.188 & 1.165 & 1.154 & 1.149 & &\(+0.015\) \\
 & \(4/3\) & \(0\) & 2 & 1.328 & 1.328 & 1.329 & 1.329 & &\(-0.004\) \\
 & \(32/15\) & \(0\) & 2 & 2.249 & 2.204 & 2.183 & 2.171 & &\(+0.038\) \\
 & \(32/15\) & \(\pm2\) & 4 & 2.286 & 2.208 & 2.176 & 2.160 & &\(+0.027\) \\
 & \(32/15\) & \(\pm2\) & 4 & 2.655 & 2.383 & 2.285 & 2.236 & &\(+0.103\) \\
 & \(7/3\) & \(\pm1\) & 4 & 2.515 & 2.422 & 2.385 & 2.367 & &\(+0.034\) \\
\bottomrule
\end{tabular}
\caption{The levels \(\frac N{4\pi}\log(\Lambda_0/\Lambda_j)\) of the critical three-state Potts model on rings of \(L=N/2\) spins, for all limits \(0<\Delta\le3\). The column ``mult.'' gives the number of eigenvalues of \(\bT_N\) in the row, which are equal at finite size.}\label{tab:levels}
\end{table}

The eigenvalue \(\Lambda_0\) gives the estimate \(\frac{3N}\pi(\log\Lambda_0-2f_PN)\) of the central charge. Its values for \(L=4,8,12\) are \(0.7880\), \(0.7970\) and \(0.7987\), to be compared with \(\cc=\frac45\). For \(L=12\) every sector contains the predicted number of levels, and the levels are well separated from the next ones. The lowest dimensions are close to their limits. Some of the higher levels are not. The difference is \(0.246\) for one of the levels at \(\frac{14}5\), \(0.212\) for the levels at \(3\) with trivial charge and \(0.151\) for another level at \(\frac{14}5\). All these differences decrease with \(L\), but at these sizes the data confirm the number of the higher levels and not their values. The levels at \(\frac95\) and \(\frac{14}5\) with charge \(\sign\) and spins \(1\) and \(0\) lie below their limits, and they have only started to increase.

\paragraph{The law of the clusters.} We enumerated all \(2^{16}\) sets \(\omega\) for \(N=M=4\) and all \(2^{24}\) for \(N=4\), \(M=6\). Lemma~\ref{lem:topology} holds for each of them, and the identities \eqref{eq:bkw} and \eqref{eq:exact} hold as identities of polynomials in \(\sqrt q\). For larger tori we computed the numbers \(Z_K(N,M)\) numerically with the row transfer matrix of the six-vertex model, and the law of the homology from them by Lemma~\ref{lem:inversion} and \eqref{eq:lawB}. For \(q=1\) and \(N=M=12\) the probability of \(\Rz\) is \(0.309764\) and that of the class \((1,0)\) is \(0.167373\). The limits are \(0.309526\) and \(0.169415\). For \(q=3\) the approach is slower. At \(N=M=12\) the two probabilities are \(0.1819\) and \(0.1245\), and the limits are \(0.1863\) and \(0.1187\).

\paragraph{The number of clusters in percolation.} Pruessner and Moloney \cite{PM} simulated site and bond percolation on the square lattice in its usual orientation, on tori with \(3\cdot10^4\times3\cdot10^4\) sites up to a change of the aspect ratio \(r\) at fixed area. They fitted the probability of exactly \(n\) clusters of class \((1,0)\) by \(A\sqrt r\,\ee^{-\alpha/r}\) on a range of aspect ratios that depends on \(n\). We evaluate \eqref{eq:Pur} with \(q=1\) and \(t=r\) at their aspect ratios and fit the same function, with the binomial variance \(P(1-P)\) as weight. Table~\ref{tab:PM} shows the result. The agreement is within about two standard errors in all cases. For \(r=1\) they also give the probability of two clusters of class \((1,1)\) or \((1,-1)\) on tori with \(10^3\times10^3\) sites, namely \(1.40(8)\cdot10^{-7}\) for site and \(1.50(10)\cdot10^{-7}\) for bond percolation. The limit \eqref{eq:Pur} is \(1.463\cdot10^{-7}\). These lattices are not the one of Theorem~\ref{thm:hom}, so the comparison also tests universality.

\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}cccccccc@{}}
\toprule
&&\multicolumn{2}{c}{from \eqref{eq:Pur}}&\multicolumn{2}{c}{site percolation \cite{PM}}&\multicolumn{2}{c}{bond percolation \cite{PM}}\\
\(n\)&range of \(r\)&\(A\)&\(\alpha\)&\(A\)&\(\alpha\)&\(A\)&\(\alpha\)\\
\midrule
1&\([0.16,\,1]\)&0.811&1.568&0.811(3)&1.568(3)&0.810(3)&1.566(3)\\
2&\([0.69,\,4]\)&0.862&7.793&0.856(3)&7.771(12)&0.868(4)&7.813(14)\\
3&\([1.44,\,6.25]\)&1.370&19.04&1.364(10)&19.02(4)&1.368(11)&19.02(5)\\
4&\([2.78,\,9]\)&2.069&33.96&2.05(2)&33.91(8)&2.10(2)&34.05(10)\\
5&\([4,\,11.11]\)&3.749&53.91&3.76(6)&53.94(16)&3.71(7)&53.82(19)\\
\bottomrule
\end{tabular}
\caption{Fits of the probability of exactly \(n\) winding clusters of class \((1,0)\) in critical percolation by \(A\sqrt r\,\ee^{-\alpha/r}\). The numbers in brackets are the errors of the last digits given in \cite{PM}.}\label{tab:PM}
\end{table}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run numerical checks of the identities, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}